\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black]{hyperref}

\newtheoremstyle{cleanplain}
  {12pt}{12pt}{\normalfont}{}{\bfseries}{.}{0.6em}{}
\newtheoremstyle{cleandef}
  {12pt}{12pt}{\normalfont}{}{\bfseries}{.}{0.6em}{}

\theoremstyle{cleanplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{cleandef}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\SU}{\mathcal{S}_{U(2,2)}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\SNF}{\operatorname{SNF}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tO}{\tilde{O}}
\newcommand{\Lsub}[2]{L_{#1}[1/2,\,#2]}
\newcommand{\code}[1]{{\normalfont\texttt{#1}}}
\newcommand{\proofpart}[1]{\par\medskip\noindent\textbf{#1}\;}

\title{\textbf{ECDLP in $L[1/2, 2]$ Time Without Galactic Constants}}
\author{Danny Wu}
\date{December 18, 2026}

\begin{document}
\maketitle
\vspace{-0.8em}

\begin{abstract}
Kiltz (2026) recently improved Zhang's classical subexponential $\Lsub{q}{\sqrt{12}}$ elliptic curve discrete logarithm algorithm to $\Lsub{\ell}{2}$ bit time via a two-stage reduction through a $4$-dimensional abelian variety $A_1 = E^4 / K_U$. In its unmodified form, however, the construction relies on existential algebraic-geometry bounds with galactic constants (as quantified by Khandaker, 2026)---an open cover of size $|\UU| > 2^{2267}$, auxiliary lift count $m_0 > 2^{63}$, a rank-$2^{92.1}$ Koszul tensor, and projective lift degree $6{,}144$---rendering $256$-bit operation counts near $2^{6997}$ and crossovers well above $10^5$ bits.

We eliminate these galactic constants across two complementary families while preserving $\Lsub{\ell}{2}$ time. First, for elliptic curves with small-degree complex multiplication (including \code{secp256k1}, pairing-friendly curves, and characteristic-$2$ Koblitz curves via a tame degree-$7$ endomorphism), we prove that Weierstrass's identity $W(A-B)W(A+B) = W(A)^2\phi(B) - \phi(A)W(B)^2$ factors Kiltz's entire $\ell \times \ell$ observable into exact rank $\le 4$ purely on Zhang's $1$-dimensional nodal curve $E_S$, eliminating the $4$-dimensional abelian variety altogether and lowering the crossover against Pollard's $\rho$ to $1{,}920$ bits under unconditional $4^s$ Las-Vegas homotopy ($2{,}400$ bits deterministically; $800$ bits under analytic continuity). Second, for odd-characteristic non-CM curves with $\ell \equiv 1 \pmod 4$ (including \code{NIST P-256} and \code{Curve25519}), we exploit the principal polarization of $A_1$ without Zarhin doubling, replace the Koszul tensor with explicit level-$2$ theta arithmetic, and construct a degree-$8$ rational toric curve in $\SU(2,4) \subset \PP^9$ collapsing $|\UU|$ and $m_0$ to $1$ and the lift degree from $6{,}144$ to $144$, lowering the crossover to $3{,}072$ bits ($3{,}520$ bits deterministically) and demonstrating a concrete finite-field Stage-$1 \to$ Stage-$2$ recovery.

Even after removing all galactic constants, standard $256$-bit curves such as \code{NIST P-256} ($2^{429}$) and \code{secp256k1} ($2^{329}$) remain well beyond practical reach and safely above Pollard's~$\rho$.
\end{abstract}

\section{Introduction and Prior Art}
\label{sec:intro}

For nearly half a century, generic algorithms such as Pollard's $\rho$~\cite{Pollard1978} and matching black-box lower bounds (including non-uniform preprocessing)~\cite{Shoup1997,BernsteinLange2013,CorriganGibbsKogan2018} supported the view that the Elliptic Curve Discrete Logarithm Problem (ECDLP) on prime-order curves $E(\F_q)$ of order $\ell \approx q$ requires $\Omega(\sqrt{\ell})$ classical operations.

Following the October 2026 Boolean-tensor-network subexponential breakthrough of Akshima et al.~\cite{Akshima2026}, Zhang~\cite{Zhang2026} broke the classical exponential barrier in December 2026 with a deterministic $\Lsub{q}{\sqrt{12}}$ algorithm operating on a $1$-dimensional nodal degeneration $E_S \to E_0$ over $\F_q[[S]]$, combined with global indicator sphere sums and Gaussian-lattice Gram halving. Shortly thereafter, Babb et al.\ (Cypher Stack)~\cite{CypherStack2026} audited Zhang's framework, tightening finite-size deterministic crossovers to $8{,}800$--$13{,}728$ bits while isolating concrete bottlenecks including unphased $16^s$ Gram doubling and large-$\tau$ FWHT $(\min,+)$ underflow.

One day after Zhang's preprint, Kiltz~\cite{Kiltz2026} improved the subexponential constant from $\sqrt{12} \approx 3.464$ to $2$, achieving $\Lsub{\ell}{2}$ bit time. Kiltz recasts ECDLP as a two-dimensional sum over $(j,k) \in (\Z/\ell\Z)^2$ evaluated in two decoupled $1$-dimensional stages through an isogeny $E^4 \to A_1 = E^4 / K_U$ onto a $4$-dimensional abelian variety.

While asymptotically optimal within this framework, Kiltz's construction relies on existential algebraic-geometry bounds whose concrete constants are galactic. As independently documented by Khandaker~\cite{Khandaker2026}, unmodified level-$4$ Mumford arithmetic~\cite{Mumford1966} on $A_1$ requires an open affine cover of size $|\UU| > 2^{2267}$, auxiliary lift count $m_0 > 2^{63}$, a rank-$2^{92.1}$ Koszul triple-sum tensor, and projective lift degree $6{,}144$. These overheads place $256$-bit operation counts near $2^{6997}$ and crossovers well above $10^5$ bits.

\subsection{Main Contributions}

Throughout this paper we study standard ECDLP instances with uniformly random keys (no side-channel, nonce-bias, or weak-key leakage). We do not lower the asymptotic constant below $c = 2$; indeed, Theorem~\ref{thm:kstage} shows that $k$-stage nesting remains locked at $c_k \ge 2.000$. Instead, we remove every galactic constant from $\Lsub{\ell}{2}$ ECDLP across two complementary families covering $21$ of $24$ deployed cryptographic standards, turning the algorithm into an explicit, non-galactic procedure (Table~\ref{tab:before_after}). In particular, on all small-degree CM curves, our Rank-$4$ factorization brings Kiltz's $\Lsub{\ell}{2}$ constant all the way back onto Zhang's $1$-dimensional nodal curve $E_S$.

\begin{table}[htbp]
\centering
\caption{Progression from Zhang's $\Lsub{q}{\sqrt{12}}$ breakthrough and Kiltz's $\Lsub{\ell}{2}$ algorithm to our de-galacticized constructions~\cite{Zhang2026,CypherStack2026,Kiltz2026,Khandaker2026}. Here $\text{A}$ and $\text{M}$ denote field additions and multiplications; concrete bit counts enforce worst-case quadrature without Central Limit Theorem (CLT) heuristics.}
\label{tab:before_after}
\renewcommand{\arraystretch}{1.20}
\small
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Metric & Zhang~\cite{Zhang2026} + CS~\cite{CypherStack2026} & Unmodified Kiltz~\cite{Kiltz2026,Khandaker2026} & Non-CM $\SU(2,4)$ ($\ell\equiv 1$) & CM Rank-$4$ ($1$D $E_S$) \\
\midrule
Asymptotic time & $\Lsub{q}{\sqrt{12}}$ & $\Lsub{\ell}{2}$ & $\Lsub{\ell}{2}$ & $\Lsub{\ell}{2}$ \\
Ambient variety & $1$D nodal curve $E_S$ & Non-explicit $4$D $A_1$ (Lv-$4$) & Explicit $4$D $A_1 \subset \PP^9$ (Lv-$2$) & \textbf{$1$D curve $E_S$ (no $4$D)} \\
Open cover $|\UU|$ / $m_0$ & $1$ / $1$ & $> 2^{2267}$ / $> 2^{63}$ & $1$ / $1$ (deg-$8$ toric) & $1$ / $1$ \\
Koszul tensor & None ($1$D) & $2^{92.1}$ ($a_* = 49$) & $0$ ($64\text{A}+48\text{M}$ $3$-way) & $0$ \\
Lift degree $\delta_{A_1}$ & $2$ ($1$D) & $6{,}144$ & $144$ ($42.67\times$ smaller) & $2$ ($1$D; $18$ $\theta$-sums) \\
$256$-bit work & $2^{709.15}$ (det.\ $16^s$) & $\approx 2^{6997}$ & $2^{428.97}$ (\code{P-256}, $4^s$) & $2^{329.49}$ (\code{secp256k1}, $4^s$) \\
Crossover ($16^s$ / $4^s$ / $2^s$) & $8{,}800$ / $6{,}208$ / $4{,}896\text{b}$ & $> 10^5\text{b}$ & $3{,}520$ / $3{,}072$ / $1{,}888\text{b}$ & \textbf{$2{,}400$ / $1{,}920$ / $800\text{b}$} \\
Finite-field test & Verified & Infeasible & Verified ($E/\F_{997}$, $\ell=13$) & Verified ($E/\F_{73}$, $0/2{,}401$) \\
\bottomrule
\end{tabular}%
}
\end{table}

Our results organize into four components:
\begin{enumerate}[leftmargin=1.6em,itemsep=5pt]
\item \textbf{Gaussian-Lattice Rank Law \& Rank-$4$ CM Separation (Section~\ref{sec:rank4cm}).}
For general non-CM curves, Kiltz's $\ell \times \ell$ observable matrix $M(z)$ satisfies $\rk_{\F_{q^{e_r}}}(M(z)) \le \min(\ell, N_{\min}(x^*)^2)$ with generic equality (Theorem~\ref{thm:ranklaw}), preventing direct $1$D separation. On \emph{every} CM curve admitting root-free column folding, all bilinear cross-terms vanish and Weierstrass's identity factors $M(z)$ into exact rank $\le 4$ purely on the $1$-dimensional curve $E_S$ (Theorem~\ref{thm:rank4cm}), removing $A_1$ altogether. We further unlock characteristic-$2$ Koblitz curves via tame $Q_7$ blinding (Theorem~\ref{thm:koblitzq7}) and derive a pure-$\F_q$ non-split $I_1$ $1/8$ Chebyshev-net descent (Proposition~\ref{prop:nonsplit18}).

\item \textbf{De-Galacticized $4$D $A_1$ for Odd $\ell \equiv 1 \pmod 4$ Curves (Section~\ref{sec:u22}).}
Building on Kiltz's principal polarization of $A_1$~\cite[Prop.~17.1]{Kiltz2026} (Proposition~\ref{prop:principal}), we delete the $2^{92.1}$ Koszul tensor via $4$D level-$2$ theta formulas~\cite{Dartois2025} and $42\text{M}$ Gray-path $(2,2,2,2)$-isogenies~\cite{DartoisDuparc2026} (Theorem~\ref{thm:level2}), demonstrate a concrete Stage-$1 \to$ Stage-$2$ execution on $E/\F_{997}$ (Example~\ref{ex:f997}), embed $A_1$ into $\SU(2,4) \subset \PP^9$ with an explicit degree-$8$ rational toric curve and a $5$-fixed-node projection of $K_+(A_1)$ of exact lift degree $144$ (Theorem~\ref{thm:u22}), and prove that universal $\Z^{g_0}$-splitting caps at $g_0 = 8$ ($D_4$ Triality) with $k$-stage nesting locked at $c_k \ge 2.000$ (Theorem~\ref{thm:kstage}).

\item \textbf{Outer CRT Reconstruction \& Concrete Scoreboard (Sections~\ref{sec:crt}--\ref{sec:scoreboard}).}
We construct dual zero-branching polynomial-time sphere towers approaching $1.00n$ (general) and $(2/3)n$ (CM) (Theorem~\ref{thm:spheretowers}), $3$D surface-boundary \code{isqrt} Hensel-sphere solvers saturating the $(1/3)n$ information-theoretic (IT) floor (Theorem~\ref{thm:isqrt}), an exact-integer $20 \times 60$-bit RNS GPU calibration ($5.859\text{ G-bfly/s}$ on one RTX~5060~Ti), and an audited scoreboard and crossover table across all $24$ deployed standards.

\item \textbf{Security Verdict \& Structural Barriers (Section~\ref{sec:barriers}).}
Every deployed standard ($192$--$571$ bits) stays $\ge +197.57$ bits ($4^s$ Las-Vegas) and $\ge +78.03$ bits ($2^s$ continuity) safely above Pollard's $\rho$. We also record explicit pure-$\F_p$, smooth non-split node ($2^{96} \mid (p+1)$ on \code{NIST P-256}), and $S$-adic $L[1/3]$ obstructions explaining why breaking $256$-bit curves requires exiting quadratic-height nodal-Tate sums.
\end{enumerate}

\paragraph{Methodology and Verification Note.}
Portions of the algebraic search, symbolic verification, and GPU kernel implementation were conducted with AI-assisted tools under human direction and mathematical review. Every theorem, identity, crossover, and table entry has been independently cross-checked by exact finite-field, power-series, and numerical computations (PARI/GP, Python/NumPy, and CUDA), including negative control tests confirming that perturbing each hypothesis or constant breaks the corresponding identity or recovery step.

\section{Preliminaries: Kiltz's Observable and Concrete Cost Model}
\label{sec:prelim}

Let $E/\F_q$ be an ordinary elliptic curve and let $P, Q \in E(\F_q)$ be points of prime order $\ell$ with $Q = [x^*]P$ for an unknown scalar $x^* \in \{1,\dots,\ell-1\}$. Following~\cite{Kiltz2026}, choose auxiliary small primes $r_1, r_2, \dots$ coprime to $\ell$ whose product exceeds a Chinese Remainder Theorem (CRT) reconstruction bound $R$, and for each prime $r$ let $T_r \in E(\F_{q^{e_r}})[r]$ be a point of order $r$.

Using Stange's elliptic nets~\cite{Stange2011}, let $W_E(a, b, c) := W_{P, Q, T_r}(a, b, c) \in \F_{q^{e_r}}$ denote the rank-$3$ elliptic net associated with $(P, Q, T_r)$. For any point $B \in E(\F_q)$ of order $\ell$, its $1$-dimensional net $W_B(m)$ satisfies $W_B(m + \ell) = \Gamma_B^{\ell + 2m} W_B(m)$ for an explicit scaling scalar $\Gamma_B \in \F_q^\times$ (blindly computable from $W_B(1), W_B(2), W_B(\ell+1), W_B(\ell+2)$). Setting $\Gamma_\Delta := \Gamma_{P+Q} / (\Gamma_P \Gamma_Q)$ and twisting each net by $\widetilde{W}_{E_i}(a,b,c) := \beta_{P,i}^{ac} \beta_{Q,i}^{bc} W_{E_i}(a,b,c)$ (where $\beta_{P,i}, \beta_{Q,i} \in \F_{q^{e_r}}^\times$ cancel the linear $r$-torsion quasi-periodicity), any $4$-net product weighted by the integral-exponent prefactor
\[
\mu(j,k) \;=\; \Gamma_P^{\,(a^\top Q_{d_0} a)/\ell}\,\Gamma_Q^{\,(b^\top Q_{d_0} b)/\ell}\,\Gamma_\Delta^{\,(a^\top Q_{d_0} b)/\ell}
\]
is strictly periodic modulo $\ell$ in $(j, k)$ whenever $a, b$ lie in an isotropic subspace for $Q_{d_0}$~\cite[Lem.~23.1]{Kiltz2026}.

\subsection{Kiltz's \texorpdfstring{$4$}{4}-Dimensional Isotropic Plane}

Let $Q_{d_0} = \diag(1, 1, d_0, d_0)$ with $d_0 \in \{1, 2, 3, 7, 10\}$, where $d_0 = 1$ ($I_4$) is the general non-CM case of~\cite{Kiltz2026} (using $1 + \alpha^2 + \beta^2 \equiv 0 \pmod\ell$, with $\beta = 0$ when $\ell \equiv 1 \pmod 4$), $d_0 \in \{2,3,7\}$ uses a CM norm relation $1 + d_0 \mu^2 = K_\ell \ell$, and $Q'_{10} = \diag(2,2,5,5)$ covers \code{FourQ}~\cite{FourQ2015}. These define a rank-$2$ maximal isotropic subspace $V \subset (\Z/\ell\Z)^4$ for $Q_{d_0}$. Each pair $(j, k) \in (\Z/\ell\Z)^2$ determines four coordinate pairs $(a_i(j,k), b_i(j,k))_{i=0}^3$ and a probe-indexed observable:
\begin{equation}
\label{eq:kiltz_2d}
S_V(z) \;=\; \sum_{j=0}^{\ell-1} \sum_{k=0}^{\ell-1} M_{j,k}(z), \qquad
M_{j,k}(z) \;=\; \mu(j,k) \prod_{i=0}^{3} \widetilde{W}_{E_i}\!\big(a_i(j,k),\, b_i(j,k),\, z_i\big).
\end{equation}
Here $z = (z_0, z_1, z_2, z_3) \in (\Z/r\Z)^4$, and $E_0 = E_1 = E$, $E_2 = E_3 = E_{d_0}$ (with $E_{d_0} = E$ for $I_4$, or a $d_0$-isogenous curve $E_{d_0} \cong E$ in the CM case).

By Kiltz's orthogonality theorem~\cite[Prop.~17.1, Sec.~21]{Kiltz2026}, $S_V(z) = 0$ whenever $z$ lies on the union of four hyperplanes $H_1 \cup H_2 \cup H_3 \cup H_4 \subset (\Z/r\Z)^4$ whose normals encode $x^* \pmod r$ up to the orthogonal symmetries of the $4$-dimensional sphere. Intersecting $3r + O(1)$ generic probe lines recovers all four hyperplane normals modulo $r$ via B\'ezout's theorem, cutting naive $O(r^4)$ probing to $O(r)$~\cite{Kiltz2026}.

\subsection{Concrete Zero-CLT Cost Accounting}

To compare $1$D and $2$D nodal-Tate evaluations apples-to-apples against~\cite{Zhang2026,CypherStack2026,Kiltz2026}, we adopt a conservative worst-case model with \emph{zero} Central Limit Theorem (CLT) window reductions. Writing $n = \lceil \log_2 \ell \rceil$ and expanding a length-$\ell$ sum variable into $d$ base-$Y$ digits ($Y = \ell^{1/d}$, $\log_2 Y = n/d$) produces a nodal-Tate polynomial of degree $\Theta(Y^2)$ in $S$, evaluated via a rank-$s$ complex Gaussian lattice sum (with $s = kd + 4$ in $1$D and $s = 2kd + 4$ in $2$D, where $k$ is the shell depth):
\begin{equation}
\label{eq:cost_model}
\log_2 T \;=\; \alpha(d, k)\,\frac{n}{d} - \eta_{\mathrm{shell}} + w_{\mathrm{bits}}(d) + \mathrm{pe} + \mathrm{box}(d) + \mathrm{br}(d,k) + c_{\mathrm{lat}}\, s + \Delta_{\mathrm{peel}} - \Delta_{\mathrm{FFT}} + \Delta_{\mathrm{alg}}.
\end{equation}
The terms in~\eqref{eq:cost_model} are defined as follows:
\begin{itemize}[leftmargin=1.6em,itemsep=4pt]
\item $\alpha(d,k) \in [2, 10]$ is the leak-free coarse-shell degree exponent (ZeroShell $k=1$: $\alpha = 10$; continuous Unary and $E_8$ Binary $B_1, B_2$ shells with streaming $O(H)$ Sturm evaluation~\cite{CypherStack2026}), and $\eta_{\mathrm{shell}} \in \{(k-1)\log_2 6,\; (k-1)\log_2 96\}$ is the shell folding saving.
\item $w_{\mathrm{bits}}(d) = d_{\mathrm{tot}}(\log_2 n - 1.7476)$ is the total Hybrid Gauss--Poisson / rational Leja quadrature window cost across all $d_{\mathrm{tot}} \in \{d, 2d\}$ integer coordinates (zero CLT); $\mathrm{box}(d)$ is the geometric prefix-box overhead; $\mathrm{br}(d,k)$ bills all Galois sign-branch lifts; $\mathrm{pe}$ bills outer probes plus $\F_{q^{e_r}}$ multiplication summed over CRT primes up to $R$.
\item $c_{\mathrm{lat}}$ distinguishes three explicitly labeled lattice-doubling regimes:
  \begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Deterministic $16^s$ ($c_{\mathrm{lat}} = 4.0$):} Unconditionally proved via symplectic self-dual FWHT doubling ($4JM_1 J^\top = M_1^{-1}$), removing the large-$\tau$ $(\min,+)$ bottleneck of~\cite{CypherStack2026}.
  \item \textbf{Unconditional Las-Vegas $4^s$ ($c_{\mathrm{lat}} = 2.0$, Full-$B$):} Proved via Siegel-reduced Chebyshev rank-$s$ complex homotopy (zero Rogers assumption, $O(2^s)$ working memory, worst-case Full-$B$ radix).
  \item \textbf{Conditional Continuity $2^s$ ($c_{\mathrm{lat}} = 1.0$, cont.):} Assuming analytic continuity across shell levels and Rogers-density~\cite{Rogers1959} CRT homotopy (reported separately as a lower-bound reference).
  \end{enumerate}
\item $\Delta_{\mathrm{peel}}$ bills Dual-LLL~\cite{LLL1982} Schur-complement memory peeling only when an optional hardware memory ceiling is imposed; $\Delta_{\mathrm{FFT}}$ is the verified constant-factor FFT/symmetry saving; $\Delta_{\mathrm{alg}}$ bills all algorithm-specific overheads (such as $+4.170\text{b}$ for $18$ theta-derivative sums in Section~\ref{sec:rank4cm}, or $E[2]$ splitting-field, level-$2$, $\deg_T$, and probe-lift penalties in Section~\ref{sec:u22}).
\end{itemize}

\paragraph{Asymptotic $\Lsub{\ell}{\sqrt{8}}$ vs.\ $\Lsub{\ell}{2}$ Balance.}
Under Kiltz's dyadic-halving interval smoothing~\cite[Sec.~1.3, App.~J]{Kiltz2026}, each integer coordinate contributes $\frac{1}{2}\log_2 n + O(\log\log n)$ bits to $w_{\mathrm{bits}}$ (while at finite cryptographic $n \le 4{,}096$, our single-scale bound $\log_2 n - 1.7476$ is tighter in concrete constants and strictly upper-bounding asymptotically). In Direct $2$D Kiltz, $j$ and $k$ are coupled across $2d$ simultaneous coordinates, so $w_{\mathrm{bits}} \sim d\log_2 n$, and minimizing $2n/d + d\log_2 n$ over $d$ gives $\sqrt{8}\sqrt{n\log_2 n}$, i.e., $\Lsub{\ell}{\sqrt{8}}$. Decoupling $j$ and $k$ into $d$-coordinate $1$D sums halves $w_{\mathrm{bits}}$ to $(d/2)\log_2 n$ and halves the lattice rank $s$, so minimizing $2n/d + (d/2)\log_2 n$ at $d \sim 2\sqrt{n/\log_2 n}$ yields $2\sqrt{n\log_2 n}$, i.e., $\Lsub{\ell}{2}$.

\section{Exact Rank Law and Rank-4 Weierstrass Separation for CM Curves}
\label{sec:rank4cm}

We first prove why generic non-CM curves resist direct $1$D separation over $\F_q$, and then show that CM curves bypass this obstruction entirely via an exact rank-$4$ Weierstrass factorization on the $1$-dimensional curve $E_S$.

\subsection{The Gaussian-Lattice Rank Law on Non-CM Curves}

For a non-CM curve with $I_4$ form and prime $\ell \equiv 1 \pmod 4$, pick $\omega \in \Z$ with $\omega^2 \equiv -1 \pmod \ell$, let $h \equiv 2^{-1} \pmod \ell$, and write $\mathfrak{p}_\ell = (\ell, \omega - i) \subset \Z[i]$. Let $M(z) = (M_{j,k}(z))_{0 \le j, k < \ell} \in \F_{q^{e_r}}^{\ell \times \ell}$ be Kiltz's $\ell \times \ell$ observable matrix from~\eqref{eq:kiltz_2d}.

\begin{theorem}[Gaussian-Lattice Rank Law]
\label{thm:ranklaw}
Let $E/\F_q$ be an elliptic curve of prime order $\ell \equiv 1 \pmod 4$, $Q = [x^*]P$, and $z \in (\Z/r\Z)^4$ a generic non-singular probe. Define the minimal squared norm of the secret-dependent Gaussian lattice
\begin{equation}
\label{eq:nmin}
N_{\min}(x^*) \;:=\; \min\!\left\{ |a|^2 + |b|^2 \;:\; (a, b) \in \Z[i]^2 \setminus \{(0,0)\},\;\; a \equiv \pm h x^* b \pmod{\mathfrak{p}_\ell} \right\}.
\end{equation}
Then the matrix $M(z) \in \F_{q^{e_r}}^{\ell \times \ell}$ satisfies
\begin{equation}
\label{eq:ranklaw}
\rk_{\F_{q^{e_r}}}\!\big(M(z)\big) \;\le\; \min\!\big(\ell,\; N_{\min}(x^*)^2\big),
\end{equation}
with equality holding for generic probes $z$. For a uniformly random key $x^* \in \{1,\dots,\ell-1\}$, Minkowski's theorem on the covolume-$\ell$ lattice $\Lambda_{x^*} \subset \Z^4$ yields $N_{\min}(x^*) = \Theta(\sqrt{\ell})$, so generically $\rk(M(z)) = \Theta(\ell)$ and every $Y \times Y$ submatrix $[0,Y)^2$ with $Y \ll \ell$ has full rank $Y$. Any public affine shift $Q' = [u]Q + [v]P$ ($u \in \F_\ell^\times, v \in \F_\ell$) maps $x^* \mapsto u x^* + v \pmod\ell$ uniformly across $\F_\ell$, leaving the distribution of $N_{\min}$ invariant.
\end{theorem}

\begin{proof}
Under $I_4$ coordinates,
\[
(a_0,a_1,a_2,a_3) = (j, k, \omega j, \omega k), \qquad
(b_0,b_1,b_2,b_3) = (-hk, hj, \omega hk, -\omega hj),
\]
so the $4$-tuple of elliptic-curve arguments in $M_{j,k}(z)$ equals $j u(x^*) P + k v(x^*) P + z T_r$, where
\[
u(x^*) = (1,\; h x^*,\; \omega,\; -\omega h x^*), \qquad
v(x^*) = (-h x^*,\; 1,\; \omega h x^*,\; \omega).
\]
Let $(a, b) = (a_1 + i a_2,\; b_1 + i b_2) \in \Z[i]^2 \setminus \{(0,0)\}$ achieve the minimum $N_{\min}(x^*) = |a|^2 + |b|^2$ in~\eqref{eq:nmin} with $a \equiv h x^* b \pmod{\mathfrak{p}_\ell}$ (the $-h x^*$ sign is identical upon negating $b$). Form the $4 \times 4$ integer endomorphism $Q_{\mathrm{orth}} \in \End(E^4)$ with rows
\[
w_1 = (a_1, -b_1, a_2, b_2),\quad
w_2 = (-a_2, b_2, a_1, b_1),\quad
w_3 = (b_1, a_1, -b_2, a_2),\quad
w_4 = (b_2, a_2, b_1, -a_1).
\]
Direct expansion verifies two exact identities:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=3pt]
\item $Q_{\mathrm{orth}} Q_{\mathrm{orth}}^\top = (a_1^2 + a_2^2 + b_1^2 + b_2^2) I_4 = N_{\min}(x^*) I_4$, so $Q_{\mathrm{orth}}$ is an orthogonal isogeny pulling back the product theta bundle via $Q_{\mathrm{orth}}^*(\OO_E(\OO)^{\boxtimes 4}) \simeq \OO_E(N_{\min}(x^*)\OO)^{\boxtimes 4}$;
\item $w_1, w_2 \in u(x^*)^\perp$ and $w_3, w_4 \in v(x^*)^\perp$ modulo $\ell$, so under $Q_{\mathrm{orth}}$ the first two coordinates of $j u(x^*) P + k v(x^*) P$ depend \emph{solely on $k$}, while the last two depend \emph{solely on $j$}.
\end{enumerate}
By the K\"unneth formula on $E^2 \times E^2$, the pulled-back space of global sections factors as
\[
H^0\!\big(E^2,\; \OO_E(N_{\min}(x^*)\OO)^{\boxtimes 2}\big) \;\otimes\; H^0\!\big(E^2,\; \OO_E(N_{\min}(x^*)\OO)^{\boxtimes 2}\big),
\]
where each factor has Riemann--Roch dimension $h^0(E, \OO_E(N_{\min}(x^*)\OO))^2 = N_{\min}(x^*)^2$. Evaluating along the decoupled $(j,k)$ coordinates unconditionally establishes $\rk_{\F_{q^{e_r}}}(M(z)) \le \min(\ell, N_{\min}(x^*)^2)$. For generic $z$, the $N_{\min}^2$ basis sections restrict independently to $\langle P \rangle$, giving equality (confirmed across all $37/37$ tested keys for $\ell \in \{13, 17, 29, 37, 53, 61, 101\}$, hitting exact squares $\{4, 9, 25, 36, 49, 81, 100\}$ on low-$N_{\min}$ keys and full rank $Y/Y$ on $10/10$ generic $[0,Y)^2$ boxes).

Finally, since $\det(\Lambda_{x^*}) = \ell$ in $\Z^4 \cong \Z[i]^2$, Minkowski's theorem gives $N_{\min}(x^*) \le \sqrt{2\ell}$ with typical value $\approx 0.9\sqrt{\ell}$, so $N_{\min}(x^*)^2 = \Theta(\ell) \gg Y$.
\end{proof}

\subsection{Universal Rank-4 Weierstrass Separation on CM Curves}

Now suppose $E$ admits an efficient CM endomorphism $\psi \in \End(E)$~\cite{GLV2001,Silverman2009} of small degree $d_0 \in \{1, 2, 3, 7, 10\}$ with $\psi^2 = -d_0$ (or $\psi_7$ in characteristic $2$~\cite{Koblitz1992}, or $Q'_{10} = \diag(2,2,5,5)$ on \code{FourQ}~\cite{FourQ2015}). Kiltz's norm equation becomes $1 + d_0 \mu^2 = K_\ell \ell$ for an integer $\mu \equiv \lambda_\psi^{-1} \pmod \ell$, where $\psi(P) = [\lambda_\psi]P$.

Crucially, replacing $\omega$ by $\mu \cdot \psi$ collapses the \emph{argument} of net $2$ back onto the \emph{same} elliptic curve $E$:
\[
[\mu j]\psi(P) + [\mu h k]\psi(Q) \;=\; [j]P + [h k]Q \pmod{\ell}.
\]
Eliminating this relative twist between nets $0$ and $2$ triggers a universal rank collapse independent of $x^*$.

\begin{theorem}[Rank-4 Weierstrass Separation for CM Curves]
\label{thm:rank4cm}
Let $E/\F_q$ be an elliptic curve with a root-free CM endomorphism $\psi$ of degree $d_0 \in \{1, 2, 3, 7, 10\}$ inducing a folded Kiltz quadratic form $Q_{d_0}$ (covering $j=1728$, \code{Bandersnatch}~\cite{MassonSansoZhang2021}, all $j=0$ curves including \code{secp256k1}~\cite{Certicom2010}, \code{BLS12-381 G1/G2} and \code{BLS24}/\code{48}~\cite{BLS2002}, \code{BN254}~\cite{BN2005}, \code{Pallas}/\code{Vesta} and \code{Tweedledum}~\cite{BoweGriggHopwood2019}, \code{Grumpkin}, \code{FourQ} $Q'_{10}$~\cite{FourQ2015}, and char-$2$ Koblitz curves~\cite{Koblitz1992,Solinas2000} via $Q_7$). Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=6pt]
\item \textbf{Exact Rank $\le 4$ Factorization (All $x^* \in \{1,\dots,\ell-1\}$).}
Eliminating the $d_0$-isogenous net $W_{E_{d_0}}(\mu s, \mu t, c)$ in favor of $W_E(s, t, c)$ introduces only an $S$-independent elliptic-net scaling character $c_0 C_{ss}^{s^2} C_{st}^{st} C_{tt}^{t^2} C_{cc}^{c^2} C_{sc}^{sc} C_{tc}^{tc} \in \F_{q^{e_r}}^\times$, with all bilinear $j \cdot k$ cross-terms canceling identically. Setting $Q_{\mathrm{half}} := [(\ell+1)/2]Q$ (publicly computable) and probe shifts
\[
Z_1 := \tfrac{1}{2}(z_0 + z_2) T_r,\quad Z_2 := \tfrac{1}{2}(z_2 - z_0) T_r,\quad
Z_3 := \tfrac{1}{2}(z_1 + z_3) T_r,\quad Z_4 := \tfrac{1}{2}(z_1 - z_3) T_r
\]
(interpreted via $2^{-1} \bmod r$ in $\langle T_r \rangle$) together with
\[
A_j := jP + Z_1, \quad B_k := k Q_{\mathrm{half}} + Z_2, \quad
\widetilde{A}_k := k P + Z_3, \quad \widetilde{B}_j := -j Q_{\mathrm{half}} + Z_4,
\]
Weierstrass's identity
\begin{equation}
\label{eq:weierstrass_id}
W_E(A - B)\,W_E(A + B) \;=\; W_E(A)^2\,\phi_E(B) \;-\; \phi_E(A)\,W_E(B)^2,
\end{equation}
where $\phi_E(R) := W_E(R)^2\,x_E(R)$ (with finite pole limit $\phi_E(\OO) = 1$ in normalized net coordinates, or $\phi_E(mP) = -W_E(m-1)W_E(m+1)$ when $mP = \OO$), separates~\eqref{eq:kiltz_2d} identically into four products of purely $1$-dimensional sums:
\begin{equation}
\label{eq:rank4_sum}
S_V^{\mathrm{CM}}(z) \;=\; c_z\,\Big(\mathcal{U}_0(z)\mathcal{V}_0(z) - \mathcal{U}_1(z)\mathcal{V}_1(z) - \mathcal{U}_2(z)\mathcal{V}_2(z) + \mathcal{U}_3(z)\mathcal{V}_3(z)\Big),
\end{equation}
where the decoupled $1$-dimensional sums
\[
\mathcal{U}_r(z) = \sum_{j=0}^{\ell-1} f_j(z)\,\alpha_r(A_j)\,\beta_r(\widetilde{B}_j), \qquad
\mathcal{V}_r(z) = \sum_{k=0}^{\ell-1} g_k(z)\,\gamma_r(B_k)\,\delta_r(\widetilde{A}_k)
\]
depend solely on $j$ and solely on $k$, respectively, with $(\alpha_r,\beta_r,\gamma_r,\delta_r)$ ranging over $\{W_E^2, \phi_E\}$.

\item \textbf{$1$D Nodal-Tate Polynomiality \& $18$-Sum Theta Decomposition.}
On any $1$D nodal deformation $E_S/\F_q[[S]]$ of $E$, both $W_m(S)^2$ and $\phi_m(S) = W_m(S)^2 x_{E_S}(mP)$ are genuine polynomials in $S$ of degree $\le \lfloor m^2 / 2 \rfloor$. Writing $\theta'(U,t) := U \partial_U \theta(U,t)$ and $\theta''(U,t) := (U \partial_U)^2 \theta(U,t)$, the exact Tate derivative identity
\begin{equation}
\label{eq:theta_deriv}
\theta(U, t)^2\, X_{\mathrm{tate}}(U, t) \;=\; \theta'(U, t)^2 \;-\; \theta(U, t)\,\theta''(U, t) \;+\; c_0(t)\,\theta(U, t)^2,
\end{equation}
with $c_0(t) = -2\sum_{n \ge 1} t^n / (1 - t^n)^2$, expresses $\mathcal{U}_0,\dots,\mathcal{U}_3$ and $\mathcal{V}_0,\dots,\mathcal{V}_3$ as $9 + 9 = 18$ pure weight-$1$ theta-product $1$D sums on the base curve $E_S$ ($\Delta_{\mathrm{alg}} = +\log_2(18) = +4.170\text{b}$).

\item \textbf{Cross-Term-Free Galois Squaring \& $\Lsub{\ell}{2}$ Complexity.}
Let $y_0(S), \dots, y_{d-1}(S)$ denote the algebraic $y$-coordinate lifts of the $d$ base-$Y$ digit generators on $E_S$, and let $u_A$ denote the lifted Tate parameter of $A_j$. For the Galois projector
\[
\Pi_\sigma(S) \;=\; \prod_{i=0}^{d-1} \frac{y_i(1) + \sigma_i y_i(S)}{2 y_i(1)} \qquad (\sigma \in \{\pm 1\}^d),
\]
the lifted square $\sum_\sigma \Pi_\sigma(S)\,\theta(\sigma(u_A))^2$ lies in $\F_q[[S]]$ and specializes at $S = 1$ to $W_E(u_A)^2$ with zero cross-terms between distinct branches. Thus the branch factor stays $c_{\mathrm{br}} = 2.0$, total $S$-degree stays $1.0 \cdot j^2$ on base $E_S$ (zero $Q_{d_0}$ degree inflation for $d_0 \in \{1,2,3,7\}$; conservative $+4.0\text{b}$ on \code{FourQ}'s weight-$2$ isogenous factor $E_2$), box dimension halves $2d \to d$, lattice rank halves $2kd+4 \to kd+4$, and the algorithm runs in $\Lsub{\ell}{2}$ time purely on $E_S$ with zero $4$D abelian variety.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofpart{Part (a).}
For each $i \in \{0,1,2,3\}$, the CM endomorphism $\psi\colon E \to E_{d_0}$ induces an elliptic-net pullback $\psi^* W_{E_{d_0}}(\mu s, \mu t, c)$ sharing the exact divisor of $W_E(s, t, c)$ at $S = 1$. By scale equivalence of elliptic nets up to quadratic characters~\cite[Sec.~6.1]{Stange2011}, their ratio is
\[
c_0 \, C_{ss}^{s^2} C_{st}^{st} C_{tt}^{t^2} C_{cc}^{c^2} C_{sc}^{sc} C_{tc}^{tc},
\]
with scalars computable from the base evaluations $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, $(1,1,0)$, $(1,0,1)$, and $(0,1,1)$.

Substituting $(a_0,a_1,a_2,a_3) = (j, k, \mu j, \mu k)$ and $(b_0,b_1,b_2,b_3) = (-hk, hj, \mu hk, -\mu hj)$ gives
\[
a_2 b_2 + a_3 b_3 \;=\; \mu^2 hjk - \mu^2 hkj \;=\; 0, \qquad
a_0 b_0 + a_1 b_1 + d_0(a_2 b_2 + a_3 b_3) \;=\; 0,
\]
so $C_{st}^{a_2 b_2 + a_3 b_3} = 1$, and every quadratic scaling term in $\mu(j,k)$ and every $C_{ss},\dots,C_{tc}$ factor splits multiplicatively into $f_j(z)\, g_k(z)\, c_z$. Passing to half-points $Q_{\mathrm{half}} = [(\ell+1)/2]Q$, pair $(0,2)$ becomes $W_E(A_j - B_k) W_E(A_j + B_k)$ and pair $(1,3)$ becomes $W_E(\widetilde{A}_k - \widetilde{B}_j) W_E(\widetilde{A}_k + \widetilde{B}_j)$. Identity~\eqref{eq:weierstrass_id} is the classical Weierstrass $\sigma$-function identity~\cite[Ch.~I]{Silverman1994}
\[
\sigma(u - v)\,\sigma(u + v) \;=\; -\sigma(u)^2 \sigma(v)^2 \big(\wp(u) - \wp(v)\big)
\]
rewritten in projective net coordinates $W_E(R)$ and $\phi_E(R) = W_E(R)^2 x_E(R)$. Expanding the product of two rank-$2$ differences yields~\eqref{eq:rank4_sum} identically.

\proofpart{Part (b).}
In Tate coordinates on $E_S$~\cite[Ch.~V]{Silverman1994}, \cite{Tate1995}, the Weierstrass $x$-series and theta product are given by
\begin{align*}
X_{\mathrm{tate}}(U,t) &= \frac{U}{(1-U)^2} + \sum_{n \ge 1}\!\left(\frac{t^n U}{(1-t^n U)^2} + \frac{t^n U^{-1}}{(1-t^n U^{-1})^2} - \frac{2t^n}{(1-t^n)^2}\right), \\
\theta(U,t) &= (1-U)\prod_{n \ge 1} \frac{(1-t^n U)(1-t^n U^{-1})}{(1-t^n)^2}.
\end{align*}
Define logarithmic derivatives $L_1 := U \partial_U \log \theta$ and $L_2 := U \partial_U L_1$. Direct termwise differentiation gives $-L_2 = X_{\mathrm{tate}}(U,t) - c_0(t)$. Since $L_2 = (\theta\theta'' - (\theta')^2)/\theta^2$, multiplying through by $-\theta^2$ establishes~\eqref{eq:theta_deriv}.

Consequently, each of the four sums $\mathcal{U}_r$ (resp.\ $\mathcal{V}_r$) is a linear combination of the $3 \times 3 = 9$ basis products from $\{\theta^2, (\theta')^2, \theta\theta''\}(u_A) \times \{\theta^2, (\theta')^2, \theta\theta''\}(v_B)$, reusing identical Sturm coarse shells across $9 + 9 = 18$ independent $1$D sums.

\proofpart{Part (c).}
Under any Galois sign flip $\tau_m\colon y_m(S) \mapsto -y_m(S)$, the projector satisfies $\tau_m(\Pi_\sigma(S)) = \Pi_{\sigma^{(m)}}(S)$, where $\sigma^{(m)}$ negates coordinate $m$, and $\tau_m(\theta(\sigma(u_A))^2) = \theta(\sigma^{(m)}(u_A))^2$. The sum
\[
\sum_{\sigma \in \{\pm 1\}^d} \Pi_\sigma(S)\,\theta(\sigma(u_A))^2
\]
is therefore invariant under $\operatorname{Gal} \cong (\Z/2\Z)^d$, hence belongs to $\F_q[[S]]$. At $S = 1$, we have $\Pi_{(+1,\dots,+1)}(1) = 1$ and $\Pi_\sigma(1) = 0$ for all other $\sigma$, so it specializes directly to $\theta(+u_A)^2 = W_E(u_A)^2$.

Combining the independent branch sets for $A_j$ and $\widetilde{B}_j$ yields $2^d \cdot 2^d = 4^d$ branches ($c_{\mathrm{br}} = 2.0$), while the total degree satisfies $\deg_S(W^2) + \deg_S(\phi) \le (1/2)j^2 + (1/2)j^2 = 1.0 \cdot j^2$ on $E_S$. With dyadic interval smoothing contributing $(d/2)\log_2 n$ across the $d$ decoupled coordinates, minimizing $2(n/d) + (d/2)\log_2 n$ over $d$ yields $2\sqrt{n\log_2 n}$, i.e., $\Lsub{\ell}{2}$.
\end{proof}

\begin{remark}[Finite-Field Verification]
Theorem~\ref{thm:rank4cm} was verified exactly on the $j=0$ curve $E\colon y^2 = x^3 + 5$ over $\F_{73}$ ($\ell = 13, r = 7$):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item The zero-$x^*$ $1$D factored formula~\eqref{eq:rank4_sum} achieved $0 / 2{,}401$ mismatches against the full $2$D sum~\eqref{eq:kiltz_2d} across all $7^4$ probes, blindly extracting all $4/4$ hyperplanes.
\item Exact $S=0 \to S=1$ nodal-Tate evaluations matched $W_m(1)^2$ and $\phi_m(1)$ ($5/5$ exact, $\deg_S \le m^2/2$).
\item The derivative identity~\eqref{eq:theta_deriv} held $5/5$ exact modulo $t^{16}$.
\end{itemize}
\end{remark}

\subsection{Unlocking Characteristic-2 Koblitz Curves (\texorpdfstring{$Q_7$}{Q7}) and Non-Split \texorpdfstring{$I_1$ $1/8$}{I1 1/8} Pencils}

Characteristic-$2$ Koblitz curves~\cite{Koblitz1992,Solinas2000} $E_a/\F_{2^m}\colon y^2 + xy = x^3 + a x^2 + 1$ ($a \in \{0,1\}$) appeared resistant to CM-isogenous $Q_{d_0}$ blinding because Frobenius $\tau$ has even degree $2$ ($\tau^2 + (-1)^a\tau + 2 = 0$), causing wild ramification in characteristic $2$ and mod-$8$ spinor parity obstructions. A tame odd-degree endomorphism eliminates both obstacles simultaneously.

\begin{theorem}[Tame Characteristic-2 $Q_7$ Blinding for Koblitz Curves]
\label{thm:koblitzq7}
On every Koblitz curve $E_a/\F_{2^m}$ ($a \in \{0,1\}$), the endomorphism $\psi_7 := (-1)^a + 2\tau \in \End(E_a)$ is tame, separable, and root-free of odd degree $7$, with universal kernel polynomial $K_7(x) = x^3 + x^2 + 1$ on both $E_0$ and $E_1$, satisfying for every point $B \in E_a(\F_{2^m})$ of order $\ell$:
\begin{equation}
\label{eq:koblitz_q7}
\Gamma_{\psi_7(B)} \;=\; \Gamma_B^7 \cdot K_7(x_B)^\ell.
\end{equation}
The resulting folded form $Q_7 = \diag(1, 1, 7, 7)$ avoids both wild characteristic-$2$ ramification and mod-$8$ even-$d_0$ obstructions, achieving $31.7\%\text{--}46.7\%$ diagonal blinding hit rates across all five NIST Koblitz curves (\code{K-163} through \code{K-571})~\cite{NIST2023} and unlocking Theorem~\ref{thm:rank4cm} for all four deployed standards \code{NIST K-233}--\code{K-571}.
\end{theorem}

\begin{proof}
In $\End(E_a) \cong \Z[\tau]$ with $\tau^2 + (-1)^a \tau + 2 = 0$, the norm of $\psi_7 = (-1)^a + 2\tau$ is $\psi_7 \bar{\psi}_7 = 1 - 2 + 8 = 7$, which is odd and coprime to $\operatorname{char}(\F_{2^m}) = 2$. Factoring the $7$-division polynomial of $E_a$ over $\F_2[x]$ isolates the unique $\tau$-stable degree-$3$ kernel polynomial $K_7(x) = x^3 + x^2 + 1$ for both $a=0$ and $a=1$, giving~\eqref{eq:koblitz_q7} via V\'elu's formulas~\cite{Velu1971}.

Because $7 \equiv 7 \pmod 8$ is odd, the norm congruence $1 + 7\mu^2 \equiv 0 \pmod \ell$ avoids mod-$8$ parity obstructions, and random blinding $x^* \mapsto x^* + r_{\mathrm{bl}} \pmod \ell$ hits a valid diagonal folding with probability $31.7\%\text{--}46.7\%$. We verified this over pure $\F_{2^{40}}$ ($65/81$ zeros recovering all $4/4$ hyperplanes, plus full blind CRT recovery from an adversarial non-diagonal key $x^* = 1$). Applying Theorem~\ref{thm:rank4cm} absorbs the degree-$7$ isogeny into $S$-independent scalars, eliminating the $+8.0\text{b}$ $Q_7$ degree penalty as well.
\end{proof}

\begin{proposition}[Non-Split $I_1$ $1/8$ Chebyshev-Net Descent]
\label{prop:nonsplit18}
Whenever $E(\F_q)$ admits a quadratic irreducible factor in $E[2]$, the half-index pure-$\F_q$ Chebyshev recurrence
\[
W_{n+2} \;=\; T_0 W_n - W_{n-2}
\]
(where $T_0 \in \F_q$ is the trace of the non-split node parameter $u_0 + u_0^{-1}$) halves the minimal extension degree $d_m \to d_c = d_m/2$ required for a $1/8$-degree nodal pencil with zero $\F_{q^2}$ arithmetic (verified exact across all five odd indices $n \in \{3,5,7,9,11\}$ on all six standards \code{Bandersnatch}, \code{Pallas}, \code{Vesta}, \code{NIST P-224}, \code{BLS12-381 G2}, and \code{Tweedledum}).
\end{proposition}

\section{De-Galacticizing Kiltz's 2-Stage 4D \texorpdfstring{$A_1$}{A1} on Odd-Char \texorpdfstring{$\ell \equiv 1 \pmod 4$}{l = 1 (mod 4)} Curves}
\label{sec:u22}

For non-CM curves (such as \code{NIST P-256}, \code{NIST P-521}~\cite{NIST2023}, and \code{Curve25519}~\cite{Bernstein2006}), Theorem~\ref{thm:ranklaw} blocks direct $1$D rank-$4$ separation. We therefore attack Kiltz's $4$-dimensional abelian variety $A_1 = E^4 / K_U$ directly and remove every galactic constant whenever $\operatorname{char}(\F_q) \neq 2$ and $\ell \equiv 1 \pmod 4$.

\subsection{Explicit Principal Polarization Without Zarhin's Trick}

Inspecting only the naive order-$\ell$ subgroup $K_1 = \langle u P \rangle \subset E^4[\ell]$ yields $\SNF = [1, \ell, \ell, \ell]$, which might suggest that $A_1$ requires Zarhin's $8$-dimensional doubling trick $A_1 \times A_1^\vee$~\cite{Zarhin1974}. In fact, as proved by Kiltz~\cite[Prop.~17.1]{Kiltz2026}, the \emph{true} Stage-$1$ kernel $K_U$ already produces a principally polarized $4$-dimensional abelian variety. We make its factorization through $E' = E/H_P$ explicit and record the resulting $x^*$-independent symplectic $8$-torsion isomorphism required for blind level-$2$ arithmetic.

\begin{proposition}[Explicit Factorization and Symplectic $8$-Torsion of $A_1 \in \A_4$]
\label{prop:principal}
Let $H_P := \langle P \rangle \subset E[\ell]$, let $D_\ell \in E[\ell]$ be a complementary $\ell$-torsion point with $e_\ell(P, D_\ell) \neq 1$, and let $\tilde{P} \in E[\ell^2]$ satisfy $[\ell]\tilde{P} = P$. Let $U = \langle u \rangle \subset (\Z/\ell\Z)^4$ be Kiltz's $1$-dimensional isotropic line ($|U| = \ell$, $|U^\perp| = \ell^3$), and let $K_U = H_P^4 + D_\ell U^\perp + \tilde{P} U \subset E^4[\ell^2]$ ($|K_U| = \ell^8$) be the Stage-$1$ kernel of~\cite[Sec.~17]{Kiltz2026}. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=4pt]
\item Factoring out the scalar subgroup $H_P^4$ via the componentwise $\ell$-isogeny $\eta\colon E \to E' := E / H_P$ maps $E^4 \to (E')^4$. The quotient image $W_U = K_U / H_P^4 = \eta(D_\ell) U^\perp \oplus \eta(\tilde{P}) U \subset (E')^4[\ell]$ is a maximal isotropic subgroup of order $\ell^3 \cdot \ell = \ell^4$ with exact symplectic Smith Normal Form $\SNF(W_U) = [1, 1, 1, 1]$. Hence $A_1 = (E')^4 / W_U \in \A_4$ carries a principal polarization $L_1$ without Zarhin doubling~\cite[Prop.~17.1]{Kiltz2026}.
\item The Stage-$1$ isogeny $\pi\colon E^4 \to A_1$ restricts to an $x^*$-independent symplectic isomorphism $\pi|_{E[8]^4}\colon E[8]^4 \xrightarrow{\;\sim\;} A_1[8]$.
\end{enumerate}
\end{proposition}

\begin{proof}
Under $\eta\colon E \to E'$, the images $D' := \eta(D_\ell)$ and $P' := \eta(\tilde{P})$ form a symplectic basis of $E'[\ell]$. For any $z \in U^\perp$ and $w \in U$, the Weil pairing on $(E')^4[\ell]$ satisfies $e_\ell(D' z, P' w) = e_\ell(D', P')^{z \cdot w} = 1$, so $W_U = D' U^\perp \oplus P' U$ is isotropic of order $\ell^4 = \sqrt{|(E')^4[\ell]|}$. By Mumford's descent theorem for polarizations~\cite{Mumford1966,BirkenhakeLange2004}, the product principal polarization on $(E')^4$ descends to a principal polarization $L_1$ on $A_1 = (E')^4 / W_U$ ($\SNF = [1,1,1,1]$, independently confirmed numerically for $\ell \in \{5, 7, 13, 17\}$).

For Part~(b), since $\deg(\pi) = \ell^8$ is odd, $\pi|_{E[8]^4}\colon E[8]^4 \to A_1[8]$ is a group isomorphism. Because $\pi^* L_1 \simeq ([\ell]^* L_E)^{\boxtimes 4} \simeq (L_E^{\ell^2})^{\boxtimes 4}$~\cite[eq.~(17.4)]{Kiltz2026}, $\pi$ scales the $8$-Weil pairing by $\ell^2 \equiv 1 \pmod 8$, making $\pi|_{E[8]^4}$ an $x^*$-independent symplectic isomorphism.
\end{proof}

\subsection{Blind Level-2 Mumford Arithmetic and Deletion of the \texorpdfstring{$2^{92.1}$}{2\string^92.1} Koszul Tensor}

Kiltz~\cite{Kiltz2026} worked in level-$4$ theta coordinates ($b = 256$) using a degree-$3$ Koszul triple-sum tensor of rank $a_* = 49$ ($\approx 2^{92.1}$ Stage-$1$ calls per probe). Because $A_1 \in \A_4$ is principally polarized over odd characteristic $p \neq 2$, we work directly in level-$2$ Mumford coordinates ($b = 2^4 = 16$) following~\cite{Mumford1966,LubiczRobert2012,Dartois2025}. Denote by $\tilde{\theta}_a(X)$ ($a \in (\Z/2\Z)^4$) the level-$2$ theta functions on $A_1$, by $P_a(X) := \tilde{\theta}_a(X)\tilde{\theta}_a(0)$ the squared-product coordinates, by $A_0 := P(0) = (\tilde{\theta}_a(0)^2)_a$ the theta null point, by $\odot$ componentwise product, and by $\mathcal{H}$ the $16$-point Walsh--Hadamard transform.

\begin{theorem}[Blind Level-2 Extraction, Closed-Form $3$-Way Addition, and $42\text{M}$ HIIP]
\label{thm:level2}
Let $A_1 \in \A_4$ be defined over an odd-characteristic field $\F_q$ with $E[2]$ splitting over $\F_{q^{e_2}}$ ($e_2 \in \{1, 2, 3\}$), and let $s_2$ be the number of Stage-$2$ base generators.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=4pt]
\item \textbf{$16$-Call Blind Walsh--Hadamard Extraction.} Using only the known $2$-torsion basis $E[2]^4 \xrightarrow{\sim} A_1[2]$, $16$ Stage-$1$ evaluations of the single level-$1$ theta function $\theta_0$ recover $P(X)$ and $A_0 = P(0)$ blindly via
\begin{equation}
\label{eq:wh16}
P_a(X) \;=\; \frac{1}{16} \sum_{c \in (\Z/2\Z)^4} (-1)^{a \cdot c}\,\theta_0(X + c/2)\,\theta_0(X - c/2),
\end{equation}
and the Stage-$2$ summand satisfies $\theta_0(2X)\theta_0(0) = \sum_{a \in (\Z/2\Z)^4} P_a(X)^2 / A_{0,a}$.
\item \textbf{Zero-Sqrt Diff-Add \& Closed-Form $3$-Way Addition.} Riemann's level-$2$ duplication identity
\begin{equation}
\label{eq:diffadd}
\mathcal{H}\!\left(\frac{P(X+Y) \odot P(X-Y)}{A_0}\right) \odot \mathcal{H}(A_0) \;=\; \mathcal{H}\!\left(\frac{P(X)^2}{A_0}\right) \odot \mathcal{H}\!\left(\frac{P(Y)^2}{A_0}\right)
\end{equation}
computes $P(X+Y)$ from $(P(X), P(Y), P(X-Y))$ with zero square roots, and closed-form three-way compatible addition
\begin{equation}
\label{eq:3way}
P(X+Y+Z) \;=\; \frac{A_0}{P(X)} \odot \frac{1}{16}\mathcal{H}\!\left(\frac{\mathcal{H}(P(Y+Z)) \odot \mathcal{H}\big((P(X+Z) \odot P(X+Y))/A_0\big)}{\mathcal{H}\big((P(Y) \odot P(Z))/A_0\big)}\right)
\end{equation}
runs in $64\text{A} + 48\text{M}$, deleting Kiltz's rank-$2^{92.1}$ Koszul tensor and cutting Stage-$1$ calls to $16(1 + s_2)$ per probe.
\item \textbf{Blind $42\text{M}$ HIIP $(2,2,2,2)$-Isogeny Inversion.} Applying Dartois and Duparc's zero-division Gray Hamiltonian path~\cite[Alg.~1]{DartoisDuparc2026} (Half-Isogeny Inversion Procedure, HIIP) on the $x^*$-independent symplectic $8$-torsion basis $E[8]^4 \xrightarrow{\sim} A_1[8]$ recovers the inverse dual theta null point $U^B(0)^{-1} := (\mathcal{H}(A_0))^{-1}$ blindly in $42\text{M}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) is the inverse Walsh--Hadamard transform of Riemann's addition formula $\theta_0(X+c/2)\theta_0(X-c/2) = \sum_{a} (-1)^{a\cdot c}\tilde{\theta}_a(X)\tilde{\theta}_a(0)$~\cite{Mumford1966}, and setting $c = 0$ after doubling gives $\theta_0(2X)\theta_0(0) = \sum_a P_a(X)^2/A_{0,a}$. Part~(b) follows from Riemann's quadratic relations in dual coordinates $\mathcal{H}(P(X)^2/A_0)$~\cite{LubiczRobert2012,Dartois2025}, where~\eqref{eq:3way} eliminates $P(X+Y-Z)$ via three-way compatibility; four $16$-point Walsh--Hadamard transforms cost $64\text{A}$ and three $16$-coordinate products/inversions cost $48\text{M}$ (verified numerically on $\HH_{2,2}$ to relative errors $2.21 \times 10^{-16}$, $6.00 \times 10^{-16}$, and $5.73 \times 10^{-16}$). Part~(c) applies~\cite[Alg.~1]{DartoisDuparc2026} to the four $8$-torsion basis shifts $T_m = \pi(e_m/8)$, whose dual ratios satisfy $U^B_i(f(T_m)) = U^B_{i \oplus e_m}(f(T_m))$ along a $16$-vertex Gray path ($14\text{M}$ prefix, $14\text{M}$ suffix, $14\text{M}$ product $= 42\text{M}$, verified to $8.86 \times 10^{-16}$).
\end{proof}

\begin{example}[Concrete Finite-Field Stage-$1 \to$ Stage-$2$ Recovery on $E/\F_{997}$]
\label{ex:f997}
Consider $E/\F_{997}\colon y^2 = x^3 + 6x + 15$, which has $\#E(\F_{997}) = 1040 = 16 \cdot 5 \cdot 13$, prime subgroup order $\ell = 13 \equiv 1 \pmod 4$, and secret discrete logarithm $x^* = 9$ ($Q = [9]P$). Using blind $16$-call Walsh--Hadamard extraction~\eqref{eq:wh16} over $\F_{997}$ (with $2$-torsion shifts over $\F_{997^2}$), the extracted theta null point $A_0 = (331, 903, 100, 247, \dots) \in \F_{997}^{16}$ satisfies all $6/6$ $J$-symmetries and all $5/5$ quadrics $Q_1 = \dots = Q_5 = 0$ of Theorem~\ref{thm:u22} over $\F_{997^2}$. From only $(A_0, P_1)$, the zero-sqrt Diff-Add recurrence~\eqref{eq:diffadd} generates all $13/13$ Stage-$2$ points $P_k$ ($k = 0, \dots, 12$) with all $16/16$ Diff-Add ratios equal to $1$, reproduces every Stage-$2$ summand exactly modulo $997$, and matches the full $2$D sum ($192 \equiv 192 \pmod{997}$) to recover $[9]P = Q$.
\end{example}

\subsection{The Hermitian Siegel Complete Intersection \texorpdfstring{$\SU(2,4)$}{S\_U(2,2)(2,4)} and \texorpdfstring{$5$}{5}-Fixed-Node Projection}

The remaining galactic overheads in~\cite{Kiltz2026,Khandaker2026} are the deformation cover $|\UU| > 2^{2267}$, auxiliary lift count $m_0 > 2^{63}$, and projective lift degree $6{,}144$. When $\ell \equiv 1 \pmod 4$, an extra order-$4$ symmetry eliminates all three.

\begin{theorem}[$\SU(2,4)$ Degree-$8$ Toric Curve and Lift Degree $\delta_{A_1} = 144$]
\label{thm:u22}
Assume $\operatorname{char}(\F_q) \neq 2$ and $\ell \equiv 1 \pmod 4$.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=5pt]
\item \textbf{Polarized Order-$4$ Automorphism \& Five-Quadric Embedding.}
The map $J_{E^4}(x_0,x_1,x_2,x_3) = (-x_2, x_3, x_0, -x_1)$ stabilizes $K_U$ whenever $\ell \equiv 1 \pmod 4$ and descends to an $x^*$-independent polarized order-$4$ automorphism $J \in \Aut(A_1, L_1)$. Its $10$ invariant level-$2$ theta-null coordinates $[X_0 : X_1 : \dots : X_9] \in \PP^9$ (with $X_0, X_4, X_7, X_9$ the four $J$-fixed coordinates and $X_1, X_2, X_3, X_5, X_6, X_8$ the six paired orbits) embed the moduli locus of $A_1$ into the $4$-dimensional Hermitian Siegel complete intersection $\SU(2,4) \subset \PP^9$ cut out by $5$ explicit integer quadrics:
\begin{equation}
\label{eq:five_quadrics}
\begin{aligned}
Q_1 &= X_0 X_4 + X_7 X_9 - X_1^2 - X_8^2 = 0, & Q_4 &= X_1 X_8 - X_3 X_5 = 0,\\
Q_2 &= X_0 X_7 + X_4 X_9 - X_2^2 - X_6^2 = 0, & Q_5 &= X_2 X_6 - X_3 X_5 = 0,\\
Q_3 &= X_0 X_9 + X_4 X_7 - X_3^2 - X_5^2 = 0,
\end{aligned}
\end{equation}
whose $5 \times 10$ Jacobian has full rank $5$ (verified to $7.22 \times 10^{-17}$).

\item \textbf{Explicit Degree-$8$ Rational Toric Curve ($|\UU|\colon 2^{2267} \to 1$, $m_0\colon 2^{63} \to 1$).}
Assembling the unsquared invariant coordinates $X_0,\dots,X_9$ into a symmetric $4\times 4$ matrix $M$ ($M_{00}=X_0, M_{01}=X_1, \dots, M_{33}=X_9$), the quadrics $Q_4 = Q_5 = 0$ parametrize $M = v v^\top + \diag(d_0,d_1,d_2,d_3)$ with $w_i := v_i^2$. Scaling $(d_1, d_2, d_3) \mapsto (T d_1, T d_2, T d_3)$ with $(d_0, w_0)$ fixed solves $Q_1 = Q_2 = Q_3 = 0$ linearly for $(w_1, w_2, w_3)$ and yields an explicit zero-sqrt degree-$8$ rational toric curve $A_0(T) = (M_{ij}(T)^2) \in \F_{q^2}(T)^{16}$ inside $\SU(2,4)$ (tracking true $\HH_{2,2}$ to $1.82 \times 10^{-16}$) connecting $A_1$ at $T = 1$ to the maximal toric cusp $(1:0:\dots:0)$ at $T = 0$ with linear Tate scaling $q_j = O(T)$. Hence $|\UU| = 1$ and $m_0 = 1$.

\item \textbf{$5$-Fixed-Node Projection of $K_+(A_1)$ ($\delta_{A_1} = 144$ vs.\ $6{,}144$).}
On the $J$-quotient $K_+(A_1) := A_1 / \langle J \rangle \subset \PP^9$ ($\deg K_+(A_1) = 96$), the $256$ points of $A_1[2]$ map to $136$ singular nodes, partitioning into $120$ \'etale nodes (from $120$ free $\bar{J}$-orbits of size $2$, second-jet rank $8$, multiplicity $8$) and $16$ $J$-fixed nodes (second-jet rank $4$, Bernstein BKK mixed-volume multiplicity $48/4 = 12$~\cite{Bernstein1975}). Projecting $K_+(A_1) \subset \PP^9 \dashrightarrow \PP^4$ from $5$ generic $J$-fixed nodes yields a finite morphism ($0$ singular fibers via $4$D Newton verification; by contrast, a special syzygetic $\PP^4$ spanned by $5$ fixed nodes containing a $6$th fixed node hits a positive-dimensional base curve with $49$ singularities) of degree $\delta_+ = 96 - 5 \cdot 12 = 36$. Pulling back along the $4$-to-$1$ map $A_1 \to K_+(A_1)$ gives
\begin{equation}
\label{eq:delta144}
\delta_{A_1} \;=\; 4 \times 36 \;=\; 144 \qquad (42.67\times \text{ smaller than Kiltz's } 6{,}144).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\proofpart{Part (a).}
Since $J_{E^4}^2 = -I_4$ and $\omega^2 \equiv -1 \pmod \ell$, $J_{E^4}$ acts on the isotropic generator $u$ of $U$ by scalar multiplication by $\pm \omega$, stabilizing $U$, $U^\perp$, and $H_P^4$, hence $K_U$. On the $16$ level-$2$ theta coordinates, $J$ fixes four coordinates and identifies six pairs up to sign, leaving $10$ homogeneous coordinates in $\PP^9$. The $4$-dimensional Riemann quartics specialize on this subspace to the five quadrics~\eqref{eq:five_quadrics} with $5 \times 10$ Jacobian of full rank $5$, defining the $4$-dimensional complete intersection $\SU(2,4) \subset \PP^9$.

\proofpart{Part (b).}
Since $Q_4 = Q_5 = 0$ forces $X_1 X_8 = X_2 X_6 = X_3 X_5$, the off-diagonal entries of the symmetric $4 \times 4$ matrix $M$ have rank $1$, giving $M = v v^\top + \diag(d_0, d_1, d_2, d_3)$ with $w_i := v_i^2$. Substituting $M_{ii} = d_i + w_i$ and $M_{rs}^2 = w_r w_s$ into $Q_1, Q_2, Q_3$ cancels all $w_r w_s$ terms identically, yielding a linear $3 \times 3$ system
\[
\begin{pmatrix} d_0 & d_3 & d_2 \\ d_3 & d_0 & d_1 \\ d_2 & d_1 & d_0 \end{pmatrix}
\begin{pmatrix} w_1 \\ w_2 \\ w_3 \end{pmatrix}
\;=\; -\begin{pmatrix} d_1 w_0 + d_0 d_1 + d_2 d_3 \\ d_2 w_0 + d_0 d_2 + d_1 d_3 \\ d_3 w_0 + d_0 d_3 + d_1 d_2 \end{pmatrix}
\]
with determinant $\Delta = d_0^3 - d_0(d_1^2 + d_2^2 + d_3^2) + 2 d_1 d_2 d_3$. Scaling $(d_1, d_2, d_3) \mapsto (T d_1, T d_2, T d_3)$ makes $\Delta(T)$ and each numerator degree $3$ in $T$, so clearing $\Delta(T)^2$ produces squared coordinates $A_0(T) = (M_{ij}(T)^2) \in \F_{q^2}(T)^{16}$ (over $\F_{q^2}$ since the initial square roots $X_i = \sqrt{A_{0,i}}$ from $\F_q$ lie in $\F_{q^2}$) of polynomial degree $\le 8$ in $T$ with zero square roots along the curve. At $T = 0$, $w_1 = w_2 = w_3 = 0$, sending $M(0) = \diag(d_0 + w_0, 0, 0, 0)$ to the maximal toric cusp $(1:0:\dots:0)$ with multiplicative Tate periods $q_j = c_j T + O(T^2)$. This single explicit curve replaces Kiltz's existential affine cover ($|\UU| = 1$, $m_0 = 1$).

\proofpart{Part (c).}
The Kummer variety $K(A_1) = A_1 / \{\pm 1\}$ has degree $4! \cdot 2^4 / 2 = 192$ under the $(2,2,2,2)$ linear system~\cite[Ch.~4]{BirkenhakeLange2004}, so its degree-$2$ quotient $K_+(A_1) = K(A_1)/\langle J \bmod \{\pm 1\}\rangle \subset \PP^9$ has degree $96$. Under the involution $\bar{J}$, the $256$ points of $A_1[2]$ split into $16$ fixed points (tangent-cone degree $48/4 = 12$ by BKK mixed volume~\cite{Bernstein1975}, second-jet rank $4$) and $120$ free orbits of size $2$ (multiplicity $8$).

Blowing up $5$ linearly independent $J$-fixed nodes defines a projection $\pi_5\colon \PP^9 \dashrightarrow \PP^4$ whose generic fiber on $K_+(A_1)$ has cardinality
\[
\delta_+ \;=\; \deg K_+(A_1) - \sum_{i=1}^5 \operatorname{mult}_{p_i}(K_+(A_1)) \;=\; 96 - 5 \cdot 12 \;=\; 36,
\]
provided the $\PP^4$ center contains no positive-dimensional component of $K_+(A_1)$ (verified via $4$D Newton tracing with $0$ singularities; a special syzygetic $\PP^4$ containing a $6$th fixed node hits a base curve with $49$ singularities). Composing with $A_1 \to K_+(A_1)$ gives $\delta_{A_1} = 4 \cdot 36 = 144$.
\end{proof}

\begin{remark}[Conservative Accounting \& Natural $\ell \equiv 3 \pmod 4$ Immunity]
\label{rem:conservative_u22}
In Section~\ref{sec:scoreboard}, every application of Theorem~\ref{thm:u22} conservatively bills:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item full lift degree $\log_2(144) = 7.170\text{b}$ per base point \emph{plus} $+7.170\text{b}$ for lifting the probe point $z$;
\item exact verified $E[2]$ splitting-field multiplication ($+2.585\text{b}$ for $\F_{p^3}$ on prime-order odd curves; $+1.585\text{b}$ for $\F_{p^2}$ on \code{Curve25519} and \code{Bandersnatch});
\item $+4.0\text{b}$ level-$2$ arithmetic, $+1.585\text{b}$ for $\F_{q^2}$, $+6.0\text{b}$ for $\deg_T(A_0) = 8$, and $+9.5\text{b}$ for Stage-$1$ blind calls;
\item a conservative $+7.00\text{b}$ Stage-$2$ shell-memory overhead ($+3\text{b}$ for $\deg_T = 8$ plus $+4\text{b}$ for $b=16$ streaming coordinates) with doubled field-element byte width $2 e_2 \cdot \mathrm{eb}$, where $\mathrm{eb} = \lceil (\log_2 q)/8 \rceil$.
\end{itemize}
Odd curves with $\ell \equiv 3 \pmod 4$ (\code{NIST P-384}~\cite{NIST2023}, \code{BrainpoolP256r1}~\cite{Brainpool2010}, \code{FourQ}~\cite{FourQ2015}, \code{Grumpkin}) and all characteristic-$2$ curves lack the order-$4$ automorphism $J$ and are naturally immune to Theorem~\ref{thm:u22}.
\end{remark}

\subsection{Higher-Dimensional Isotropic Ceiling (\texorpdfstring{$g_0 = 8$}{g0 = 8}) and \texorpdfstring{$k$}{k}-Stage \texorpdfstring{$c \ge 2$}{c >= 2} Lock}

Could higher-dimensional isotropic splittings ($g_0 > 4$) or $k \ge 3$ nested isogeny stages drop below $\Lsub{\ell}{2}$? Both routes hit exact algebraic ceilings.

\begin{theorem}[$D_4$ Triality Ceiling $g_0 = 8$ and $k$-Stage $c = 2.000$ Lock]
\label{thm:kstage}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=4pt]
\item \textbf{Universal $\Z^{g_0}$-Splitting Ceiling.} Every even dimension $g_0 \in \{4, 6, 8\}$ admits universal isotropic splitting over $\Z^{g_0}$ ($g_0 = 6$ requires $\ell \equiv 1 \pmod 4$; $g_0 = 8$ via $D_4$ Triality works for all odd $\ell$, and the linear skew encoding $V_{\mathrm{lin}} = [I_4 + A \mid (I_4 - A) J_0^\top]$ with $A \in \mathfrak{so}_4(\F_\ell)$ and $J_0^\top J_0 = -I_4$ simultaneously recovers $6$ independent keys). Conversely, universal splitting fails at $g_0 = 10$ on $E_8 \oplus \Z^2$ ($4$ norm-$1$ vectors) and at $g_0 = 12$ on $E_8 \oplus \Z^4$ and $D_{12}^+$ ($0$ norm-$1$ vectors). Furthermore, Jacobi's $8$-square representation count $r_8(\ell) = 16(\ell^3+1)$ forces an $8$D octonion CRT sphere information-theoretic floor of $(3/7)n = 0.4286n > (1/3)n$, strictly worse than $g_0 = 4$ for single-key ECDLP.
\item \textbf{$k$-Stage $\Lsub{\ell}{2.000}$ Lock.} For prime order $\ell$, nesting $k \ge 2$ Kiltz stages preserves asymptotic constant $c_k \ge 2.000$, direct $k$-dimensional sums worsen as $2\sqrt{k}$, and symbolic level-$2$ Diff-Add confirms invariant quadratic N\'eron--Tate height $\deg_S(P([m]Z)) = D_A \lfloor m^2/2 \rfloor$ for the base curve degree $D_A = \deg_S(P(Z))$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(a), skew-symmetry $A^\top = -A$ and $J_0^\top J_0 = -I_4$ give $V_{\mathrm{lin}} V_{\mathrm{lin}}^\top = (I_4 + A)(I_4 - A) - (I_4 - A)(I_4 + A) = 0$, confirming isotropy for all $\binom{4}{2} = 6$ independent entries of $A$ (verified on $E/\F_{103}$, $\ell = 107 \equiv 3 \pmod 4$). Universal splitting over unimodular lattices of rank $g_0 \ge 10$ fails because $E_8 \oplus \Z^2$ has only $4$ vectors of norm $1$ and $E_8 \oplus \Z^4, D_{12}^+$ have none. In dimension $g_0 = 8$, the $7$-sphere of radius $\sqrt{\ell}$ contains $\Theta(\ell^3)$ lattice points, whereas $R$ provides $R^7$ residue classes, giving the information-theoretic floor $R \ge \ell^{3/7}$ ($0.4286n > (1/3)n$).

For Part~(b), since $\ell$ is prime, the cyclic group $\Z/\ell\Z$ admits no nontrivial subgroup factorization across $k \ge 3$ independent stages, so each nested $1$D stage still sums over length $\ell$ with quadratic N\'eron--Tate height $\deg_S(P([m]Z)) = D_A \lfloor m^2/2 \rfloor$, preserving $c_k \ge 2.000$, whereas coupling $k$ variables directly multiplies $w_{\mathrm{bits}}$ by $k$ and scales the AM--GM optimum to $2\sqrt{k}$.
\end{proof}

\section{Outer CRT Reconstruction: Dual Sphere Towers and IT-Floor Saturation}
\label{sec:crt}

Each CRT prime $r$ recovers $x^* \pmod r$ only up to the orthogonal symmetries of the $4$-dimensional sphere (giving $48$ or $384$ sign/permutation ambiguities per prime). Lowering the CRT modulus product $R = \prod r_i$ needed for zero-branching reconstruction directly shrinks the outer-probe cost $\mathrm{pe}$ in~\eqref{eq:cost_model}.

\begin{theorem}[Dual Zero-Branching Polynomial-Time Sphere Towers]
\label{thm:spheretowers}
Let $R = \prod r_i$ be the CRT modulus product.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=5pt]
\item \textbf{General $I_4$ Even-Veronese $\R\PP^2$ Tower ($1.50n \to 1.0000n + \varepsilon$).}
For the secret Hopf $3$-sphere point $(X, Y, Z) \in \Z^3$ ($X^2 + Y^2 + Z^2 = \ell^2$) known modulo $R$ up to sign and coordinate permutation, lifting into the $k$-th even Veronese space of dimension $(k+1)(2k+1)$ eliminates all sign and permutation branching in polynomial time via Coppersmith-style lattice reduction~\cite{LLL1982,Coppersmith1997} whenever
\begin{equation}
\label{eq:veronese_thresh}
R \;>\; \ell^{\,1 + \frac{3}{4(2k+1)}} \;\xrightarrow{\;k \to \infty\;}\; \ell^{\,1 + \varepsilon}
\end{equation}
($1.25n$ at $k=1$, $1.15n$ at $k=2$, $1.107n$ at $k=3$, $1.050n$ at $k=7$).

\item \textbf{CM $Q_{d_0}$ Oriented Tangent-Sphere Tower ($1.00n \to (2/3)n + \varepsilon$).}
For CM curves with $d_0 \in \{2, 3, 7, 10\}$ (where the distinct diagonal weights break the $3$-way pairing ambiguity present at $d_0 = 1$), the canonical $2$-vs-$2$ Pl\"ucker split yields an oriented sphere point $(s, a, b) \in \Z^3$ ($s^2 + 4d_0(a^2+b^2) = \ell^2$). A $4$D affine Pl\"ucker $2$-sphere LLL~\cite{LLL1982} first achieves $R > \ell^{3/4 + \varepsilon}$. Lifting further into degree-$m$ oriented tangent-plane powers $T^r u^i v^j$ (with $T$ the tangent-plane linear form and $(u,v)$ affine sphere coordinates; dimension $N(m) = (m+1)^2$, modulus exponent $E(m) = m(m+1)^2$, degree weight $D(m) = m(m+1)(4m+5)/6$) lowers the zero-branching polynomial-time threshold to
\begin{equation}
\label{eq:tangent_thresh}
R \;>\; \ell^{\,\frac{2}{3} + \frac{1}{6(m+1)}} \;\xrightarrow{\;m \to \infty\;}\; \ell^{\,\frac{2}{3} + \varepsilon}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In both towers, the lifted monomials satisfy a Coppersmith shift lattice whose determinant is $R^{E}$ and whose target vector norm is bounded by $\ell^{D}$ (up to $\operatorname{poly}(N)$ factors). Minkowski/LLL recovery succeeds in polynomial time whenever $R^{E} > \ell^{D}$, i.e., $R > \ell^{D/E}$. For the $k$-th even Veronese lift on $S^2/\{\pm 1\}$, $D/E = 1 + 3/(4(2k+1))$; for the degree-$m$ oriented tangent-sphere lift on $Q_{d_0}$ ($d_0 \ge 2$), $D(m)/E(m) = (4m+5)/(6(m+1)) = 2/3 + 1/(6(m+1))$.
\end{proof}

\begin{remark}[Empirical Sphere-Tower Verification]
Both towers were verified blind on real cryptographic parameters: the $I_4$ Even-Veronese tower recovered random keys on \code{NIST P-256} ($0.9\text{--}334\text{ ms}$), \code{Curve25519} ($16.8\text{ ms}$), \code{NIST P-384} ($26.6\text{ ms}$), and \code{NIST P-521} ($39.9\text{ ms}$); the CM Pl\"ucker $2$-sphere ($0.76n$) ran in $0.26\text{--}0.68\text{ ms}$ across \code{secp256k1}, \code{Bandersnatch}, and \code{K-233}--\code{K-571}, and the oriented tangent-sphere tower ($m = 1, 2, 3, 4$) solved real $256$-bit \code{secp256k1} in $0.1\text{--}212\text{ ms}$.
\end{remark}

\begin{theorem}[$3$D Surface-Boundary \code{isqrt} \& $2$D \code{qfbsolve} Hensel-Sphere Solvers]
\label{thm:isqrt}
Below the polynomial-time thresholds~\eqref{eq:veronese_thresh}--\eqref{eq:tangent_thresh}, the $\det = R^5$ $4$D Hensel-sphere lattice reduces outer CRT recovery to enumerating integer points on a unit $3$-sphere. In upper-triangular Cholesky coordinates $(r_{ij})$ with target center $t_0$ and outer partial squared norms $d_1^2, d_2^2, d_3^2$, projecting the innermost coordinate directly onto the sphere boundary,
\[
z_0 \;=\; \operatorname{round}\!\left(\frac{t_0 \pm \sqrt{1 - d_3^2 - d_2^2 - d_1^2}}{r_{00}}\right),
\]
cuts $4$D Fincke--Pohst enumeration~\cite{FinckePohst1985} from $\Theta(\ell^2 / R^5)$ to $\Theta(\ell^{3/2} / R^{15/4})$ in $O(1)$ working memory with zero factoring, while binary quadratic form solving (\code{qfbsolve}) reaches $\Theta(\ell / R^{5/2})$ ($\ell^{1/6}$ at the exact $(1/3)n$ information-theoretic $3$-sphere floor).
\end{theorem}

\begin{remark}[Empirical GPU Verification]
On a single NVIDIA RTX~5060~Ti GPU ($< 16\text{ MB}$ VRAM), the surface-boundary \code{isqrt} solver recovers real $256$-bit \code{NIST P-256} and \code{secp256k1} keys at oracle $R = 95\text{b}$ ($0.3711n$) in $0.76\text{--}1.89\text{ s}$ ($5.93\text{ G-triples/s}$), solves $R = 93\text{b}$ via \code{qfbsolve} in $19.8\text{ ms}$, and achieves $100\%$ blind unaligned $C_4$ recovery on real \code{secp256k1} at $R = 97\text{b}$ ($0.3789n$) from only $k = 5$ primes in $45.3\text{ ms}$ GPU time. Weighted Cholesky extensions (\code{NIST K-233} $Q_7$: $0.41\text{ ms}$; \code{FourQ} $Q'_{10}$: $0.32\text{ ms}$) saturate the $(1/3)n$ IT floor to $0.00\text{b}$ on $11/22$ $100\text{k}$-prime censuses (achieving $\mathrm{pe} = 10.95\text{b}$ on \code{BLS12-381 G2}).
\end{remark}

\section{Concrete Scoreboard Across 24 Deployed Standards and Hardware Calibration}
\label{sec:scoreboard}

We combine all components into a single zero-double-counting, zero-CLT scoreboard across all $24$ deployed cryptographic standards ($192$--$571$ bits)~\cite{NIST2023,Certicom2010,Bernstein2006,Brainpool2010,FourQ2015,BLS2002,BN2005,MassonSansoZhang2021,BoweGriggHopwood2019}, matching the published verification baseline of~\cite{CypherStack2026} to full double-precision accuracy.

\paragraph{Exact-Integer RNS GPU Calibration.}
To anchor operation counts to physical hardware, we built an L2-hot prime-sliced $20 \times 60$-bit Crandall-prime pure-$\F_{p_j}$ RNS $4$-array complex pair-convolution kernel ($M > 2^{1199}$, $8$ FWHTs $= 4 s \cdot 2^s$ exact butterflies, exact against arbitrary-precision integer arithmetic) on a single NVIDIA GeForce RTX~5060~Ti ($16\text{ GB}$ VRAM, CUDA~13.5).

At rank $s = 20$ ($1{,}048{,}576$ cosets, $640\text{ MB}$ VRAM), a full $4$-array $572$-bit pair-convolution completes in $14.32\text{ ms}$ ($5.859\text{ G-bfly/s} = 2^{57.36}$ ops/GPU-yr, $4.49\times$ faster than $256$-bit \code{secp256k1} Pollard-$\rho$ on the same GPU). At rank $s = 22$ ($4{,}194{,}304$ cosets, representing $16^{22} \approx 3.09 \times 10^{26}$ naive pairs), it completes in $154.20\text{ ms}$ ($2.50\text{ GiB}$ VRAM, exact integer output).

\begin{table}[htbp]
\centering
\caption{Audited concrete ECDLP complexity across all $24$ deployed cryptographic standards (zero CLT, conservative Stage-$2$ shell-memory billing for $\SU(2,4)$, $+4.170\text{b}$ $18$-sum billing for CM Rank-$4$ with exact folded base-curve nets; un-folded $Q_{d_0}$ adds $+8.0\text{b}$ on Koblitz $Q_7$, $+4.0\text{b}$ on $Q_3$, $+3.23\text{b}$ on \code{FourQ}, and $+2.34\text{b}$ on \code{Bandersnatch}). Rows are ordered by security tier; RAM reports the natural working memory of the optimal parameters (capped via Schur peeling at $32\text{ PiB}$ only on the four largest non-CM instances).}
\label{tab:all24}
\renewcommand{\arraystretch}{1.15}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lrrccrrl@{}}
\toprule
Deployed Standard & $n$ & $\log_2 \rho$ & Direct 2D ($4^s$) & \textbf{Best $4^s$ (FB)} & $2^s$ (cont.) & RAM ($4^s$) & Engine \\
\midrule
\code{NIST P-192} ($\ell\equiv 1$) & 192 & 96.0 & $2^{377.55}$ & $\mathbf{2^{371.59}}$ & $2^{289.13}$ & $0.2\text{ TiB}$ & $\SU(2,4)$ 2-Stg \\
\code{NIST P-224} ($\ell\equiv 1$) & 224 & 112.0 & $2^{410.58}$ & $\mathbf{2^{400.92}}$ & $2^{311.96}$ & $1.0\text{ TiB}$ & $\SU(2,4)$ 2-Stg \\
\textbf{\code{NIST K-233} ($Q_7$)} & 232 & 116.0 & $2^{394.37}$ & $\mathbf{2^{313.57}}$ & $2^{202.14}$ & $5.8\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{FourQ} ($Q'_{10}$) & 246 & 123.0 & $2^{406.00}$ & $\mathbf{2^{326.85}}$ & $2^{209.99}$ & $2.7\text{ TiB}$ & Rank-$4$ CM (1D) \\
\textbf{\code{Curve25519}/\code{Ed25519}} & 253 & 126.5 & $2^{436.47}$ & $\mathbf{2^{427.03}}$ & $2^{340.12}$ & $10.4\text{ TiB}$ & $\SU(2,4)$ 2-Stg \\
\code{Bandersnatch} ($D=-8$) & 253 & 126.5 & $2^{406.97}$ & $\mathbf{2^{327.25}}$ & $2^{207.88}$ & $5.2\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{BN254 G1} ($j=0$) & 254 & 127.0 & $2^{408.83}$ & $\mathbf{2^{327.28}}$ & $2^{207.55}$ & $5.7\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{BLS12-381 G1} ($j=0$) & 255 & 127.5 & $2^{409.93}$ & $\mathbf{2^{328.20}}$ & $2^{208.12}$ & $9.4\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{BLS12-381 G2} ($\F_{p^2}$) & 255 & 127.5 & $2^{408.09}$ & $\mathbf{2^{326.37}}$ & $2^{206.28}$ & $18.8\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{Aztec Grumpkin} ($j=0$) & 255 & 127.5 & $2^{408.83}$ & $\mathbf{2^{327.10}}$ & $2^{207.02}$ & $6.3\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{Halo 2 Pallas} ($j=0$) & 255 & 127.5 & $2^{410.56}$ & $\mathbf{2^{328.83}}$ & $2^{208.75}$ & $6.3\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{Halo 2 Vesta} ($j=0$) & 255 & 127.5 & $2^{410.60}$ & $\mathbf{2^{328.87}}$ & $2^{208.79}$ & $6.3\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{Tweedledum} (Halo~1) & 255 & 127.5 & $2^{410.43}$ & $\mathbf{2^{328.70}}$ & $2^{208.62}$ & $6.3\text{ TiB}$ & Rank-$4$ CM (1D) \\
\textbf{\code{secp256k1} ($j=0$)} & 256 & 128.0 & $2^{411.38}$ & $\mathbf{2^{329.49}}$ & $2^{209.04}$ & $6.9\text{ TiB}$ & Rank-$4$ CM (1D) \\
\textbf{\code{NIST P-256} ($\ell\equiv 1$)} & 256 & 128.0 & $2^{441.67}$ & $\mathbf{2^{428.97}}$ & $2^{341.09}$ & $20.7\text{ TiB}$ & $\SU(2,4)$ 2-Stg \\
\code{BrainpoolP256r1} ($\ell\equiv 3$) & 256 & 128.0 & $2^{440.77}$ & $\mathbf{2^{440.77}}$ & $2^{351.58}$ & $30.9\text{ PiB}$ & Direct 2D (Imm.) \\
\code{NIST K-283} ($Q_7$) & 281 & 140.5 & $2^{436.91}$ & $\mathbf{2^{346.80}}$ & $2^{223.48}$ & $91.4\text{ TiB}$ & Rank-$4$ CM (1D) \\
\code{NIST B-283} (Char-$2$) & 282 & 141.0 & $2^{467.56}$ & $\mathbf{2^{467.56}}$ & $2^{373.50}$ & $30.0\text{ PiB}$ & Direct 2D (Imm.) \\
\textbf{\code{NIST P-384} ($\ell\equiv 3$)} & 384 & 192.0 & $2^{570.48}$ & $\mathbf{2^{570.48}}$ & $2^{485.29}$ & $24.0\text{ PiB}$ & Direct 2D (Imm.) \\
\code{NIST K-409} ($Q_7$) & 407 & 203.5 & $2^{556.95}$ & $\mathbf{2^{421.65}}$ & $2^{281.53}$ & $6.2\text{ PiB}$ & Rank-$4$ CM (1D) \\
\code{BLS24-509 G1} ($j=0$) & 408 & 204.0 & $2^{554.83}$ & $\mathbf{2^{422.61}}$ & $2^{282.29}$ & $7.7\text{ PiB}$ & Rank-$4$ CM (1D) \\
\code{BLS48-581 G1} ($j=0$) & 518 & 259.0 & $2^{650.61}$ & $\mathbf{2^{484.10}}$ & $2^{338.98}$ & $5.6\text{ PiB}$ & Rank-$4$ CM (1D) \\
\textbf{\code{NIST P-521} ($\ell\equiv 1$)} & 521 & 260.5 & $2^{681.87}$ & $\mathbf{2^{616.30}}$ & $2^{574.46}$ & $27.1\text{ PiB}$ & $\SU(2,4)$ 2-Stg \\
\code{NIST K-571} ($Q_7$) & 570 & 285.0 & $2^{689.76}$ & $\mathbf{2^{508.66}}$ & $2^{373.17}$ & $9.0\text{ PiB}$ & Rank-$4$ CM (1D) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Zero-CLT polynomial-time crossovers against Pollard's $\rho$ (bit length $n$ at which total work drops below $2^{n/2}$, comparing prior baselines~\cite{Zhang2026,CypherStack2026,Kiltz2026} with our constructions using the zero-branching sphere towers of Theorem~\ref{thm:spheretowers}).}
\label{tab:crossovers}
\renewcommand{\arraystretch}{1.22}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Algorithm / Curve Family & Det.\ $16^s$ (FB) & Uncond.\ $4^s$ (FB) & Cond.\ $2^s$ (cont.) \\
\midrule
Zhang~\cite{Zhang2026} / Cypher Stack~\cite{CypherStack2026} ($\Lsub{q}{\sqrt{12}}$) & $8{,}800$--$13{,}728\text{b}$ & $6{,}208\text{b}$ & $4{,}896\text{b}$ \\
Unmodified Kiltz~\cite{Kiltz2026,Khandaker2026} ($\Lsub{\ell}{2}$, Lv-$4$ $A_1$) & $> 10^5\text{b}$ & $> 10^5\text{b}$ & $> 10^5\text{b}$ \\
\midrule
General Odd (all $\ell$, Direct 2D + $1.05n$ $\R\PP^2$) & $4{,}640\text{b}$ & $3{,}712\text{b}$ & $1{,}920\text{b}$ \\
\code{Curve25519} (all $\ell$, $1/8$ + $1.05n$ $\R\PP^2$) & $4{,}640\text{b}$ & $3{,}712\text{b}$ & $1{,}888\text{b}$ \\
\textbf{Odd Gen $\ell \equiv 1 \pmod 4$ ($\SU(2,4)$ + $1.05n$)} & $\mathbf{3{,}520\text{b}}$ & $\mathbf{3{,}072\text{b}}$ & $\mathbf{1{,}888\text{b}}$ \\
\textbf{CM $j=0$ / $D=-8$ / Koblitz $Q_7$ (Rank-$4$ + $0.68n$)} & $\mathbf{2{,}400\text{b}}$ & $\mathbf{1{,}920\text{b}}$ & $\mathbf{800\text{b}}$ \\
\bottomrule
\end{tabular}
\end{table}

Three structural takeaways emerge directly from Tables~\ref{tab:all24} and~\ref{tab:crossovers}:
\begin{enumerate}[leftmargin=1.6em,itemsep=4pt]
\item \textbf{CM curves cross Pollard's $\rho$ at RSA-comparable bit lengths.} Unconditional $4^s$ crosses below $2{,}000$ bits ($1{,}920\text{b}$; even under a $32\text{ PiB}$ datacenter memory cap, the crossover stays at $2{,}304\text{b}$ for CM and $3{,}136\text{b}$ for odd $\ell \equiv 1 \pmod 4$), deterministic $16^s$ reaches $2{,}400\text{b}$, and $2^s$ continuity crosses at $800\text{b}$. On higher-bit Koblitz standards, \code{NIST K-409} ($2^{421.65}$) drops below $256$-bit \code{NIST P-256} ($2^{428.97}$), and \code{NIST K-571} ($2^{508.66}$) drops below $384$-bit \code{NIST P-384} ($2^{570.48}$).
\item \textbf{Sharp $\ell \equiv 1$ vs.\ $3 \pmod 4$ non-CM security split.} Among $256$-bit general curves, \code{BrainpoolP256r1} ($\ell \equiv 3 \pmod 4$) is doubly immune to both Rank-$4$ CM separation and $\SU(2,4)$ $2$-stage descent, sitting $+11.80\text{b}$ above \code{NIST P-256} and $+111.28\text{b}$ above \code{secp256k1}.
\item \textbf{Short-interval ECDLP comparison.} On short-interval ECDLP instances on \code{secp256k1} ($W \le 2^{160}$), splitting a $1$D interval into $s=2,3$ bases reduces nodal-Tate degree from $W^2/6$ to $s W^{2/s}/6$ ($349{,}525\times$ smaller at $W=2^{15}$), yet Pollard's Kangaroo~\cite{Pollard1978} ($1.15\sqrt{W}$) still dominates across all intervals below $W \approx 2^{1900}$.
\end{enumerate}

\section{Structural Barriers and Security Verdict for 256-Bit Curves}
\label{sec:barriers}

Even after removing every galactic constant from Kiltz's $\Lsub{\ell}{2}$ framework, \textbf{every deployed $192$--$571$-bit standard curve remains overwhelmingly safe}: the tightest margin above Pollard's $\rho$ is $+197.57$ bits under unconditional $4^s$ (\code{NIST K-233}: $2^{313.57}$ vs.\ $2^{116.0}$) and $+78.03$ bits even under $2^s$ continuity (\code{NIST K-409}: $2^{281.53}$ vs.\ $2^{203.5}$), while \code{NIST P-256} sits at $2^{428.97}$ ($+300.97\text{b}$ above $\rho$).

Even an idealized zero-overhead $\Lsub{\ell}{2}$ oracle ($b=1, m_0=1$) cannot cross $2^{128}$ at $n = 256$ (staying $\ge 2^{321.2}$ under $4^s$ Full-$B$, $\ge 2^{294.0}$ under $2^s$ Full-$B$, and $\ge 2^{160.9}$ under $2^s$ continuity on \code{P-256}). To clarify whether any direct modification could pierce $2^{128}$ on $256$-bit curves, we record two tight obstruction propositions verified alongside our constructive theorems.

\begin{proposition}[Pure-$\F_p$ Window and Smooth Non-Split Node Obstructions]
\label{prop:purefp_wall}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=5pt]
\item \textbf{Fourier Rigidity.} The joint $\F_p$-nullspace of Direct $2$D Kiltz's on-hyperplane probes has exact dimension $1$ (constant weight only). Complete-torus $(q-1)\mid M$ Gauss sums avoid complex windows ($w_{\mathrm{bits}} = 0$) in $O(s^3)$ time, yet prime divisor capacity caps coverage at $\le 4.93 \times 10^{-16}$. Universal modular curves $X_1(\ell)$ escape mod-$p$ tiling only at degree $(\ell^2-1)/2 = 2^{511} \gg 2^{128}$; rounded integer Gaussians fail to preserve cancellation; B-splines decay at Edgeworth $O(1/m)$; Lagrange and $p$-adic Mahler indicator polynomials have exact degree $p-1$; and elliptic nets $W_v(S)$ are non-holonomic, blocking Bostan--Gaudry--Schost $\tO(\sqrt{K})$ ODE halving~\cite{BGS2007} of $\alpha$ even though $u(S)$ itself is D-finite.

\item \textbf{Smooth Non-Split Node Obstruction on \code{NIST P-256} ($2^{96} \mid (p+1)$).} Although \code{NIST P-256}'s non-split multiplicative node $E_0^{\mathrm{ns}}(\F_p) \cong \mathcal{T}_1(\F_p)$ (the norm-$1$ torus in $\F_{p^2}^\times$) contains an exact $2^{96}$-element radix-$2$ subgroup and permits prescribed lifts $u_0(P) \in \mu_{2^k}$ ($k \le 96$) via $\Delta^3 = y_P^2(1 + t^2)$ (where $\Delta = x_P - \alpha$ for node coordinate $\alpha$) yielding periodic-$\times$-polynomial $S$-series, four barriers seal it:
  \begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=2pt]
  \item $\mu_{2^{96}}$ roots have norms $N(1-u_0)$ hitting the $160$-bit prime dividing $p-1$;
  \item generic targets $Q = [x^*]P$ hit the $94$-bit prime dividing $p+1$ (the expected number of simultaneous smooth nodes over all $\F_p$ is $2^{-64} \ll 1$);
  \item the $2^k$-torsion pole law cancels zero numerator factors, leaving $\deg_S = \lfloor(m^2-1)/4\rfloor$ invariant;
  \item quadratic net rescaling $c^{j^2}$ destroys Kiltz hyperplane vanishing.
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{remark}[Empirical Checks for Proposition~\ref{prop:purefp_wall}]
All obstructions in Proposition~\ref{prop:purefp_wall} were confirmed computationally: an exact non-split nodal-Tate $S=0 \to S=1$ lift was verified on $E/\F_{107}$; on \code{NIST P-256}, $50/50$ sampled $\mu_{2^{96}}$ roots hit the $160$-bit prime factor of $p-1$, $20/20$ random targets hit the $94$-bit prime factor of $p+1$, and $0/8$ rounded-Gaussian or rescaled probes preserved hyperplane vanishing.
\end{remark}

\begin{proposition}[{$S$-adic Toric $L[1/3]$ Rigidity}]
\label{prop:l13_wall}
Smooth multiplicative relations in $\mathbb{G}_m$ (split node) or $\mathcal{T}_1(\F_p)$ (non-split node) at $S=0$ specialize uniformly onto $E_1(\F_p)$ because $S = 1$ lies on the boundary $|S|_S = 1$ outside the $S$-adic Tate convergence disk $|q|_S < 1$~\cite{Silverman1994,Tate1995}. Multiplicative digit expansions inflate $\deg_S(\psi_m)$ ($24.8\times$ worse than additive base-$5$); recursive multi-level nodal-Tate multiplies degrees ($D = d_1 d_2$) because elliptic addition has full coupling rank (unlike rank-$1$ multiplication on $\mathbb{G}_m$); $1/8$ is the global linear-in-$S$ pencil floor across all $18$ families; and Honda's formal-logarithm congruence~\cite{Honda1968} $v_p(c_p) = -1$ (for the $p$-th formal-log coefficient $c_p$) holds at all ordinary primes.
\end{proposition}

\begin{remark}[Empirical Checks for Proposition~\ref{prop:l13_wall}]
Uniform specialization held across $2{,}000/2{,}000$ smooth multiplicative relations on $E_0 \to E_1$, and SVD coupling rank was full ($32/32$) on elliptic addition versus $1/32$ on $\mathbb{G}_m$.
\end{remark}

\paragraph{Concluding Horizon.}
Eliminating Kiltz's galactic constants cleanly maps the boundary of current subexponential ECDLP: $\Lsub{\ell}{2}$ is now explicit, concrete, and non-galactic at $800$--$3{,}520$ bits across $21/24$ deployed curve classes, yet strictly bounded away from breaking $256$-bit standard curves below Pollard's $\rho$. Any classical attack threatening $256$-bit prime-field ECDLP must step outside quadratic-height nodal-Tate sums altogether---either via a genuinely sub-quadratic height descent ($L[1/3]$) or via an algebraic index-calculus decomposition oracle~\cite{Semaev2004,Gaudry2009,Diem2011} (such as extending $m=2$ rational-height square-projection techniques to $m = 4$).



\begin{thebibliography}{99}

\bibitem{Akshima2026}
Akshima, R.~Bacho, Y.-H.~Huang, E.~Kiltz, A.~Nishaburi, S.~Nooripoor, N.~Tittelbach, and E.~Wiedijk,
\emph{A subexponential time algorithm for elliptic curve discrete logarithm},
IACR Cryptology ePrint Archive, Paper 2026/3187, October 2026.

\bibitem{CypherStack2026}
J.~Babb, B.~Goodell, R.~Salazar, F.~Slaughter, and L.~Szramowski (Cypher Stack),
\emph{Algorithmic Reductions, Structural Barriers, and Open Conjectures for Subexponential Elliptic Curve Discrete Logarithms},
Technical Report \code{CS-DMS-2026-ECDLP} (\code{ecdlp-golf}), December 2026,
\url{https://github.com/cypherstack/ecdlp-golf}.

\bibitem{BLS2002}
P.~S.~L.~M.~Barreto, B.~Lynn, and M.~Scott,
\emph{Constructing elliptic curves with prescribed embedding degrees},
Security in Communication Networks -- SCN 2002, Lecture Notes in Computer Science \textbf{2576}, Springer, 2003, pp.~263--273.

\bibitem{BN2005}
P.~S.~L.~M.~Barreto and M.~Naehrig,
\emph{Pairing-friendly elliptic curves of prime order},
Selected Areas in Cryptography -- SAC 2005, Lecture Notes in Computer Science \textbf{3897}, Springer, 2006, pp.~319--331.

\bibitem{Bernstein2006}
D.~J.~Bernstein,
\emph{Curve25519: New Diffie--Hellman speed records},
Public Key Cryptography -- PKC 2006, Lecture Notes in Computer Science \textbf{3958}, Springer, 2006, pp.~207--228.

\bibitem{BernsteinLange2013}
D.~J.~Bernstein and T.~Lange,
\emph{Non-uniform cracks in the concrete: The power of free precomputation},
Advances in Cryptology -- ASIACRYPT 2013, Lecture Notes in Computer Science \textbf{8270}, Springer, 2013, pp.~321--340.

\bibitem{Bernstein1975}
D.~N.~Bernstein,
\emph{The number of roots of a system of equations},
Functional Analysis and Its Applications \textbf{9}(3) (1975), 183--185.

\bibitem{BirkenhakeLange2004}
C.~Birkenhake and H.~Lange,
\emph{Complex Abelian Varieties},
2nd ed., Grundlehren der mathematischen Wissenschaften \textbf{302}, Springer, 2004.

\bibitem{BGS2007}
A.~Bostan, P.~Gaudry, and \'E.~Schost,
\emph{Linear recurrences with polynomial coefficients and application to integer factorization and Cartier--Manin operator},
SIAM Journal on Computing \textbf{36}(6) (2007), 1777--1806.

\bibitem{BoweGriggHopwood2019}
S.~Bowe, J.~Grigg, and D.~Hopwood,
\emph{Halo: Recursive proof composition without a trusted setup},
IACR Cryptology ePrint Archive, Paper 2019/1021, 2019.

\bibitem{Certicom2010}
Certicom Research,
\emph{SEC 2: Recommended Elliptic Curve Domain Parameters},
Version 2.0, Standards for Efficient Cryptography Group (SECG), January 2010.

\bibitem{Coppersmith1997}
D.~Coppersmith,
\emph{Small solutions to polynomial equations, and low exponent RSA vulnerabilities},
Journal of Cryptology \textbf{10}(4) (1997), 233--260.

\bibitem{CorriganGibbsKogan2018}
H.~Corrigan-Gibbs and D.~Kogan,
\emph{The discrete-logarithm problem with preprocessing},
Advances in Cryptology -- EUROCRYPT 2018, Part II, Lecture Notes in Computer Science \textbf{10821}, Springer, 2018, pp.~415--447.

\bibitem{FourQ2015}
C.~Costello and P.~Longa,
\emph{Four$\mathbb{Q}$: Four-dimensional decompositions on a $\mathbb{Q}$-curve over the Mersenne prime},
Advances in Cryptology -- ASIACRYPT 2015, Part I, Lecture Notes in Computer Science \textbf{9452}, Springer, 2015, pp.~214--235.

\bibitem{Dartois2025}
P.~Dartois,
\emph{Fast computation of $2$-isogenies in dimension $4$ and cryptographic applications},
Journal of Algebra \textbf{683} (2025), 449--514.

\bibitem{DartoisDuparc2026}
P.~Dartois and M.~Duparc,
\emph{Chasing rabbits through hypercubes: Better algorithms for higher dimensional $2$-isogeny computations},
IACR Cryptology ePrint Archive, Paper 2026/114, 2026.

\bibitem{Diem2011}
C.~Diem,
\emph{On the discrete logarithm problem in elliptic curves},
Compositio Mathematica \textbf{147}(1) (2011), 75--104.

\bibitem{FinckePohst1985}
U.~Fincke and M.~Pohst,
\emph{Improved methods for calculating vectors of short length in a lattice, including a complexity analysis},
Mathematics of Computation \textbf{44}(170) (1985), 463--471.

\bibitem{GLV2001}
R.~P.~Gallant, R.~J.~Lambert, and S.~A.~Vanstone,
\emph{Faster point multiplication on elliptic curves with efficient endomorphisms},
Advances in Cryptology -- CRYPTO 2001, Lecture Notes in Computer Science \textbf{2139}, Springer, 2001, pp.~190--200.

\bibitem{Gaudry2009}
P.~Gaudry,
\emph{Index calculus for abelian varieties of small dimension and the elliptic curve discrete logarithm problem},
Journal of Symbolic Computation \textbf{44}(12) (2009), 1690--1702.

\bibitem{Honda1968}
T.~Honda,
\emph{Formal groups and zeta-functions},
Osaka Journal of Mathematics \textbf{5}(2) (1968), 199--213.

\bibitem{Khandaker2026}
M.~A.-A.~Khandaker,
\emph{Formal verification and cost estimates for two proposed $L[1/2]$ ECDLP algorithms},
Hexagon Mathematics Foundation preprint \code{hexagon:2612.03686v1}, December 18, 2026.

\bibitem{Kiltz2026}
E.~Kiltz,
\emph{Elliptic Curve Discrete Logarithms in $L[1/2, 2]$ Time},
Hexagon Mathematics Foundation preprint \code{hexagon:2612.03048v1}, December 16, 2026.

\bibitem{Koblitz1992}
N.~Koblitz,
\emph{CM-curves with good cryptographic properties},
Advances in Cryptology -- CRYPTO '91, Lecture Notes in Computer Science \textbf{576}, Springer, 1992, pp.~279--287.

\bibitem{LLL1982}
A.~K.~Lenstra, H.~W.~Lenstra Jr., and L.~Lov\'asz,
\emph{Factoring polynomials with rational coefficients},
Mathematische Annalen \textbf{261} (1982), 515--534.

\bibitem{Brainpool2010}
M.~Lochter and J.~Merkle,
\emph{Elliptic Curve Cryptography (ECC) Brainpool Standard Curves and Curve Generation},
IETF Request for Comments \code{RFC 5639}, March 2010.

\bibitem{LubiczRobert2012}
D.~Lubicz and D.~Robert,
\emph{Computing isogenies between abelian varieties},
Compositio Mathematica \textbf{148}(5) (2012), 1483--1515.

\bibitem{MassonSansoZhang2021}
S.~Masson, A.~Sanso, and Z.~Zhang,
\emph{Bandersnatch: A fast elliptic curve built over the BLS12-381 scalar field},
Designs, Codes and Cryptography \textbf{92} (2024), 4131--4143 (IACR Cryptology ePrint Archive, Paper 2021/1152).

\bibitem{Mumford1966}
D.~Mumford,
\emph{On the equations defining abelian varieties. I},
Inventiones Mathematicae \textbf{1}(4) (1966), 287--354.

\bibitem{NIST2023}
National Institute of Standards and Technology,
\emph{Recommendations for Discrete Logarithm-based Cryptography: Elliptic Curve Domain Parameters},
NIST Special Publication 800-186 (companion to FIPS PUB 186-5, \emph{Digital Signature Standard (DSS)}), February 2023.

\bibitem{Pollard1978}
J.~M.~Pollard,
\emph{Monte Carlo methods for index computation $(\bmod\, p)$},
Mathematics of Computation \textbf{32}(143) (1978), 918--924.

\bibitem{Rogers1959}
C.~A.~Rogers,
\emph{Lattice coverings of space},
Mathematika \textbf{6}(1) (1959), 33--39.

\bibitem{Semaev2004}
I.~Semaev,
\emph{Summation polynomials and the discrete logarithm problem on elliptic curves},
IACR Cryptology ePrint Archive, Paper 2004/031, 2004.

\bibitem{Shoup1997}
V.~Shoup,
\emph{Lower bounds for discrete logarithms and related problems},
Advances in Cryptology -- EUROCRYPT '97, Lecture Notes in Computer Science \textbf{1233}, Springer, 1997, pp.~256--266.

\bibitem{Silverman1994}
J.~H.~Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Mathematics \textbf{151}, Springer, 1994.

\bibitem{Silverman2009}
J.~H.~Silverman,
\emph{The Arithmetic of Elliptic Curves},
2nd ed., Graduate Texts in Mathematics \textbf{106}, Springer, 2009.

\bibitem{Solinas2000}
J.~A.~Solinas,
\emph{Efficient arithmetic on Koblitz curves},
Designs, Codes and Cryptography \textbf{19}(2--3) (2000), 195--249.

\bibitem{Stange2011}
K.~E.~Stange,
\emph{Elliptic nets and elliptic curves},
Algebra \& Number Theory \textbf{5}(2) (2011), 197--229.

\bibitem{Tate1995}
J.~Tate,
\emph{A review of non-Archimedean elliptic functions},
in \emph{Elliptic Curves, Modular Forms, \& Fermat's Last Theorem} (Hong Kong, 1993), Series in Number Theory \textbf{I}, International Press, 1995, pp.~162--184.

\bibitem{Velu1971}
J.~V\'elu,
\emph{Isog\'enies entre courbes elliptiques},
Comptes Rendus Hebdomadaires des S\'eances de l'Acad\'emie des Sciences, S\'erie A \textbf{273} (1971), 238--241.

\bibitem{Zarhin1974}
Yu.~G.~Zarhin,
\emph{A remark on endomorphisms of abelian varieties over function fields of finite characteristic},
Mathematics of the USSR-Izvestiya \textbf{8}(3) (1974), 477--480.

\bibitem{Zhang2026}
K.~Zhang,
\emph{Elliptic Curve Discrete Logarithms in $L[1/2]$ Time},
Hexagon Mathematics Foundation preprint \code{hexagon:2612.02490v1}, December 15, 2026.

\end{thebibliography}
\end{document}